\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{enumitem,needspace}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}
\setlist{itemsep=3pt,topsep=5pt}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\SLD}{\mathrm{SLD}}
\newcommand{\RE}{\mathrm{RE}}
\newcommand{\coRE}{\mathrm{coRE}}
\newcommand{\cSLD}{\succeq_{\SLD}^{\mathrm c}}
\newcommand{\cRE}{\succeq_D^{\mathrm c}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\J}{\mathcal J}
\newcommand{\Om}{\Omega}
\newcommand{\Aout}[2]{\mathcal A_{#1}(#2)}
\DeclareMathOperator{\vecop}{vec}
\hypersetup{pdftitle={Complete information orders of quantum channels: equivalence and undecidability},pdfauthor={},pdfsubject={Quantum channel comparison, complement duality and computability}}
\begin{document}
\title{Complete information orders of quantum channels:\\equivalence and undecidability\thanks{The new results and proofs were discovered and developed by AI systems. Harjas Sandhu serves solely as the contact person. Independent specialist review and priority assessment are pending.}}
\author{\small Contact: Harjas Sandhu\\[2pt]
\small\href{mailto:harjas.sandhu@student.uq.edu.au}{\texttt{harjas.sandhu@student.uq.edu.au}}}
\date{11 October 2026}
\maketitle
\begin{abstract}
With arbitrary finite quantum references, relative entropy, Holevo information and SLD Fisher information induce the same channel order, reversed by complementation. This order is $\coRE$-complete, even for strictly positive rational POVMs. Its bounded entropy defect is additive and uncomputable at every fixed positive additive accuracy.
\end{abstract}

\section{Introduction}
When is one quantum channel more informative than another? A physical
answer asks whether the second output can be obtained by processing the
first. A statistical answer asks whether the first preserves every
distinction at least as well. The latter is less demanding, but apparently
ambiguous: one may compare two states by relative entropy, an ensemble by
its Holevo information, or a small perturbation by Fisher information.

We show that these statistical answers coincide when the comparison
allows every finite untouched quantum reference. In particular, the
global relative-entropy order is exactly the local symmetric logarithmic
derivative (SLD) order. This is not an ordinary passage from a function to
its Hessian: the entropy Hessian is the BKM metric, which differs from
SLD on noncommuting perturbations. The reference supplies the missing
freedom. Coherent blocks turn local SLD tests into resolvents of two
states; conversely, a reference chosen at an equality point of the entropy
comparison isolates the SLD kernel from a denominator Hessian.

The local description reveals a second structure. Taking Stinespring
complements reverses the order: the receiver that preserves more
information has an environment that preserves less. The reason is a
purification identity. For each input perturbation there is a dual phase
experiment, the same for both channels, whose environmental Fisher
information is exactly the receiver's loss. Complete comparison lets us
use that dual experiment as another admissible test.

Neither characterization makes comparison computable. We prove
$\coRE$-completeness, already for measurements with strictly positive
rational-complex effects. Every failed comparison has a finite witness,
but no computable function of the measurement pair bounds a sufficient
SLD reference dimension. More strongly, even the bounded entropy
advantage of one measurement over another cannot be computed to error
$1/4$, or to any other fixed positive rational error. Exact additivity
amplifies a small, effectively controlled witness into this fixed-error
obstruction. Theorems~\ref{thm:main} and~\ref{cor:fixederror} state the
two computability results precisely.

The reduction is dictated by the geometry of the SLD test. A measurement
output contributes an inverse Sylvester operator, so its variables are
not arbitrary noncommuting matrices: they share two positive baselines
and a spatial tensor-product structure. We first recover two local
players inside this constrained domain. Opposite Pauli representations
pin down a balanced Bell sector, and a local averaging argument turns
approximate observables into genuine game measurements. A multiplication
graph then expresses the game polynomial using only inverse Sylvester
kernels. Finally, paired measurement outcomes and additional local
measurements extend the comparison from a selected tangent subspace to
every input and tangent. Figure~\ref{fig:reduction} follows this chain.
The construction never needs the strategy or its dimension.

\begin{figure}[ht]
\centering
\[
\begin{array}{c}
\text{finite nonlocal game}\\[2pt]
\Big\downarrow\quad\text{Pauli anchor and local rounding}\\[2pt]
\text{gapped polynomial on the tensor--Jordan domain}\\[2pt]
\Big\downarrow\quad\text{multiplication graph}\\[2pt]
\text{finite inverse Sylvester kernel}\\[2pt]
\Big\downarrow\quad\text{two quadratures and global completion}\\[2pt]
\text{strictly positive rational POVM pair}
\end{array}
\]
\caption{The game determines the measurement pair, without a bound on
the strategy dimension. Low game value gives complete dominance;
a high-scoring finite strategy gives a strict violation.}
\label{fig:reduction}
\end{figure}

\paragraph{Relation to earlier work.}
Quantum less-noisy and more-capable comparisons were developed by
Watanabe~\cite{watanabe}. Hirche, Rouz\'e and Stilck Fran\c{c}a~\cite{hrf}
identify relative-entropy and Holevo comparisons and prove complete
tensorization; Hirche and Leditzky~\cite{hircheleditzky} develop their
relation to complementary channels and capacities. The distinction
between the SLD and BKM metrics belongs to the theory of monotone quantum
metrics~\cite{petz,lesniewski}. The SLD metric also describes optimized
classical Fisher information and measured chi-squared
divergence~\cite{braunsteincaves,temmeverstraete}.
Hirche's recent preprint~\cite{hirche} proves the forward complete
measured-chi-squared-to-entropy hierarchy. We supply the general reverse
implication by a saturated reference and a finite resolvent filter.
The complementary-parameter information identity of
Faist et al.~\cite{faist} is the metrological predecessor of our
common-dual-input argument.

Our external complexity input is the precise finite perfect-strategy
form of $\mathrm{MIP}^*=\mathrm{RE}$~\cite{mip}. Its finite attainment
statement matters for the quantitative result: entangled value one
alone need not be attained~\cite{slofstra}. All steps from that theorem to the measurement orders are proved
below. The main text develops the constructions and their logical
dependence; Appendices~\ref{app:anchor-estimates} and~\ref{app:entropy-margin}
contain the longer quantitative estimates.

\section{The orders and the results}\label{sec:definitions}

All logarithms in this paper are natural. Changing their base changes
numerical information units but not any order. All Hilbert spaces in
individual tests are finite dimensional; there is no uniform bound on
the dimensions of references. A state is a positive semidefinite matrix
of trace one, and is \emph{faithful} when positive definite. A channel is
a completely positive trace-preserving linear map. We use the
unnormalized Choi convention
$J(\Phi)=\sum_{i,j}|i\rangle\langle j|\otimes
\Phi(|i\rangle\langle j|)$.
Matrices with \emph{rational complex entries} have real and imaginary
parts in $\Q$.

For $W>0$, write
\begin{equation}\label{eq:omega}
 \Om_W(X)=\frac{WX+XW}{2},\qquad
 g_W(X)=\ip{X}{\Om_W^{-1}(X)}_{\HS}.
\end{equation}
For Hermitian $X$, this is the symmetric logarithmic derivative (SLD) quadratic form. In an eigenbasis of $W$,
\[
 g_W(X)=\sum_{i,j}\frac{2\abs{X_{ij}}^2}{w_i+w_j}.
\]
When $W$ and $X$ are diagonal this is $\sum_iX_{ii}^2/w_i$,
the classical Fisher information of the probability perturbation
$w_i+tX_{ii}$. Off-diagonal entries describe changes of eigenvectors;
their cost is weighted by the mean population of the two levels.
We reserve $\J_{U,V}$ for the \emph{unhalved} rectangular Sylvester operator
\begin{equation}\label{eq:sylvester}
 \J_{U,V}(Z)=UZ+ZV.
\end{equation}
Thus $\Om_W=\J_{W,W}/2$. This factor of two matters in the POVM construction.

A POVM $E=(E_i)$ on $\C^a$ has $E_i\geq0$ and $\sum_iE_i=I_a$. Its measurement channel is
\[
 \mathcal E(X)=\sum_i\Tr(E_iX)\,|i\rangle\langle i|.
\]
For an untouched reference $R$, its output on a state $\rho$ has blocks
$\rho_i^E=\Tr_a[(E_i\otimes I_R)\rho]$. Strict positivity means \emph{every} $E_i>0$.

\begin{definition}
For channels $\mathcal P,\mathcal Q$ with a common input, write $\mathcal P\cSLD\mathcal Q$ when
\begin{equation}\label{eq:sldorder}
 g_{\mathcal P_R(\rho)}(\mathcal P_R(H))
 \geq g_{\mathcal Q_R(\rho)}(\mathcal Q_R(H))
\end{equation}
for every finite reference $R$, faithful input state $\rho$, and traceless Hermitian tangent $H$, where $\mathcal P_R=\mathcal P\otimes\id_R$.
Write $\mathcal P\cRE\mathcal Q$ when
\begin{equation}\label{eq:entropyorder}
 D(\mathcal P_R(\alpha)\Vert\mathcal P_R(\beta))
 \geq D(\mathcal Q_R(\alpha)\Vert\mathcal Q_R(\beta))
\end{equation}
for every finite $R$ and every pair of input states $\alpha,\beta$.
Here $D(A\Vert B)=\Tr A(\log A-\log B)$ when $\supp A\subseteq\supp B$, and $+\infty$ otherwise, with the usual convention at zero eigenvalues.
\end{definition}
The two reference marginals in~\eqref{eq:entropyorder} may differ.
This unrestricted convention is used throughout. In~\eqref{eq:sldorder}
we restrict output matrices to the fixed support of the channel's
output on the identity, where they are faithful. For strictly positive
POVMs the output blocks of faithful inputs are already positive definite.

As a basic example, the identity channel dominates a channel that
discards its input, by data processing. This remains true with a
reference: discarding the input leaves only the reference marginal.
Taking complements exchanges these two channels. Theorem~\ref{thm:complement-reversal}
extends that elementary reversal to arbitrary channel pairs, even when
neither output can physically simulate the other.

\begin{theorem}[Undecidability]\label{thm:main}\label{thm:order-undecidability}
For finite rational-complex strictly positive POVM pairs $(E,F)$ on a
common input, the set satisfying $\mathcal E\cSLD\mathcal F$ is
$\coRE$-complete under computable many-one reductions, and its complement
is $\RE$-complete. The input dimension and outcome counts are part of
the description. The same classifications hold for unrestricted
complete Umegaki order, and for both orders on arbitrary channels given
by exact rational-complex Choi matrices.

There is no total computable function of a valid rational strictly
positive POVM pair that bounds a reference dimension sufficient to
witness every failure of its complete SLD order. In particular, these
orders are undecidable, and their dominating sets are not recursively
enumerable.
\end{theorem}

Every SLD failure has some finite witness. The reference obstruction rules out a \emph{computable sufficient bound} from the input, not finite witnesses themselves.

Here $\RE$ denotes the recursively enumerable sets: membership has
a search that eventually accepts every member, though it may run forever
on a nonmember. A set is in $\coRE$ when its complement is in $\RE$.
Completeness is under computable many-one reductions. The theorem concerns
variable dimensions and generic complex effects; it makes no hardness
claim for fixed input dimension or real matrices.

The quantitative result concerns an ordinary finite-valued functional.
For strictly positive POVMs define the target's entropy advantage by
\begin{equation}\label{eq:defectvalue}
 \mathcal V(E,F)=\sup_{R,\rho,\sigma}
 \left[D(\mathcal F_R(\rho)\Vert\mathcal F_R(\sigma))
       -D(\mathcal E_R(\rho)\Vert\mathcal E_R(\sigma))\right],
\end{equation}
where $R$ is any finite reference and $\rho,\sigma$ are faithful input
states. Every difference is between finite numbers. We prove in
Section~\ref{sec:defect} that $\mathcal V$ is bounded, nonnegative and
exactly additive under tensor products, and vanishes precisely on
dominating pairs.

\begin{theorem}[Inapproximability at fixed additive error]\label{cor:fixederror}
For every fixed rational $c>0$, there is no total algorithm that,
given a finite rational-complex strictly positive POVM pair $(E,F)$,
returns a rational $v$ satisfying
\[
 |v-\mathcal V(E,F)|\leq c.
\]
In particular this holds for $c=1/4$.
\end{theorem}

Thus the obstruction survives a fixed numerical tolerance. The proof
needs more than qualitative undecidability: a perfect-strategy sector
gives an entropy margin computable without knowing the strategy
dimension, and tensor additivity amplifies that margin. These two steps
are the purpose of Section~\ref{sec:quantitative-reduction}.

\section{Global, local and estimation comparisons}\label{sec:entropy}
For commuting states, Fisher information is the Hessian of relative
entropy, and integration along a line recovers the divergence. In the
quantum setting this argument recovers BKM information, not SLD
information. The distinction is already visible in their spectral
coefficients. Understanding how a reference removes it is the main
point of this section.

For $A>0$, let
\[
 \mathcal K_A(X)=\int_0^1A^tXA^{1-t}\,dt,\qquad
 b_A(H)=\langle H,\mathcal K_A^{-1}(H)\rangle_{\HS}
\]
be the BKM quadratic form. In an eigenbasis of $A$,
\[
 b_A(H)=\sum_{i,j}\frac{\log a_i-\log a_j}{a_i-a_j}|H_{ij}|^2,
\]
where the coefficient is $1/a_i$ when $a_i=a_j$.
The BKM and SLD forms agree for perturbations commuting with the base.
On coherences, the logarithmic mean in the BKM denominator replaces the
arithmetic mean in SLD. The reference filter below bridges these two
means.

\Needspace{19\baselineskip}
\paragraph{A two-level example.}
Take
\[
 A=\begin{pmatrix}3/4&0\\0&1/4\end{pmatrix},\qquad
 H=\frac12\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
The states $A+tH$ are faithful for $|t|<\sqrt3/2$. Substituting the two
off-diagonal entries into the spectral formulas gives
\[
 g_A(H)=4|H_{12}|^2=1,\qquad
 b_A(H)=4\log3\,|H_{12}|^2=\log3.
\]
Accordingly $D(A+tH\Vert A)=\tfrac12t^2\log3+O(t^4)$: the ordinary
entropy expansion retains the larger BKM cost of this coherence.
An independent reference state $\eta>0$ leaves both costs unchanged:
$g_{A\otimes\eta}(H\otimes\eta)=1$ and
$b_{A\otimes\eta}(H\otimes\eta)=\log3$.
The correlated reference in~\eqref{eq:saturatedpath} supplies a different
family of tests. At its unperturbed pair, relative entropy is independent
of the channel, while reference coherences give a denominator Hessian with
adjustable kernels $(a_j+a_it)^{-1}$, as in~\eqref{eq:entropyhessian}.
Concentrating their weight at $t=1$ selects the SLD coefficient
$2/(a_i+a_j)$. This extra freedom is what turns an entropy comparison
into an SLD comparison despite the numerical mismatch above.

The Holevo information of an ensemble
$\mathsf E=\{p_x,\rho_x\}$ is
$\chi(\mathsf E)=\sum_xp_xD(\rho_x\Vert\bar\rho)$, where
$\bar\rho=\sum_xp_x\rho_x$.
The measured chi-squared divergence is the supremum of the classical
Pearson divergence over finite POVMs.

\Needspace{10\baselineskip}
\begin{theorem}[Equivalent complete orders]\label{thm:information-orders}
For any finite-dimensional channels $\mathcal P,\mathcal Q$ with a
common input, the following comparisons are equivalent:
\begin{enumerate}
\item unrestricted complete Umegaki order $\mathcal P\cRE\mathcal Q$;
\item Holevo information after $\mathcal P$ is at least that after
$\mathcal Q$ for every finite ensemble with every finite untouched
reference; equiprobable binary ensembles suffice;
\item $b_{\mathcal P_R(\rho)}(\mathcal P_R(H))\geq
b_{\mathcal Q_R(\rho)}(\mathcal Q_R(H))$ for every finite reference,
faithful state and traceless Hermitian tangent;
\item complete SLD order $\mathcal P\cSLD\mathcal Q$;
\item measured chi-squared divergence after $\mathcal P$ is at least
that after $\mathcal Q$, with every finite reference and every state
pair whose denominator is faithful.
\end{enumerate}
No equality of the two reference marginals is imposed. These orders
tensorize, including for entangled inputs across the factors.
\end{theorem}

\begin{proof}[Proof of the standard links and tensorization]
The identity defining $\chi$ gives entropy-to-Holevo comparison.
To recover the local metric, an equiprobable binary ensemble is enough.
For a faithful state $A$ and traceless Hermitian $H$,
\[
 \chi\bigl(\{\tfrac12,A+tH;\tfrac12,A-tH\}\bigr)
       =\tfrac{t^2}{2}b_A(H)+o(t^2).
\]
Both states are faithful for sufficiently small $|t|$. Comparing their
Holevo information after the channels and letting $t\to0$ gives BKM
comparison. Conversely, for faithful $A,B$,
\[
 D(A\Vert B)=\int_0^1(1-t)b_{B+t(A-B)}(A-B)\,dt.
\]
Thus BKM comparison recovers entropy comparison. A common faithful
regularization recovers boundary state pairs, including a strict
violation with infinite larger divergence. These are the familiar
Hessian and affine-path formulas for Umegaki
divergence~\cite{petz,lesniewski,hrf}. In particular every failure has a
strict finite equiprobable binary Holevo witness.

For faithful $\sigma$, optimized classical chi-squared equals
$g_\sigma(\rho-\sigma)$~\cite{temmeverstraete}. To see why, put
$L=\Omega_\sigma^{-1}(\rho-\sigma)$. For a POVM $(M_j)$,
Cauchy--Schwarz gives
\[
 \sum_j\frac{[\operatorname{Tr}M_j(\rho-\sigma)]^2}
                   {\operatorname{Tr}M_j\sigma}
 \leq\operatorname{Tr}\sigma L^2=g_\sigma(\rho-\sigma),
\]
and the spectral measurement of $L$ attains equality. Tangent scaling
$\rho=\sigma+tH$ for sufficiently small $t$ proves the equivalence with
SLD order. The entropy/SLD link is proved in full below.

For tensorization, replace one channel factor at a time. The other
unprocessed inputs and already produced outputs, together with the
original reference, form an allowed untouched reference for that
replacement. Chaining the one-factor entropy inequalities proves the
product comparison~\cite{hrf}.
\end{proof}

It remains to connect entropy and SLD. The two directions use the
reference differently. An off-diagonal qubit tangent encodes a resolvent
of two states, which integrates to entropy. For the reverse direction,
we choose an entropy test that is already an equality for every channel,
then perturb its denominator. Nonnegativity forces its Hessian to have
the required sign; a finite reference filter selects the SLD coefficient.
Absorb any original reference into the channels for this argument.

First, allowing all Hermitian $H$ in \eqref{eq:sldorder} is equivalent to the traceless formulation: write $H=H_0+c\rho$, where $\Tr H_0=0$ and $c=\Tr H$. Since $\Om_A^{-1}(A)=I$ and both channels preserve trace, the added square and cross terms agree after either channel.

\subsection{From SLD to relative entropy}
The SLD inverse divides an off-diagonal entry by the sum of its two
baseline eigenvalues. Put the two states in different reference blocks:
this makes the sum involve one eigenvalue of each state. Varying their
relative block weights supplies the whole resolvent family.

For $s>0$ let $f_s(x)=(x-1)^2/(x+s)$. For positive definite $A,B$ define
\begin{equation}\label{eq:kerneldiv}
 D_{f_s}(A\Vert B)=\ip{A-B}{(L_A+sR_B)^{-1}(A-B)}_{\HS},
\end{equation}
where $L_A(X)=AX$ and $R_B(X)=XB$. In mixed eigenbases this is
\[
 \sum_{i,j}\frac{(a_i-b_j)^2}{a_i+sb_j}\abs{\langle u_i,v_j\rangle}^2.
\]
For faithful states $\rho,\sigma$, set $X=\rho-\sigma$ and append a reference qubit:
\[
 \Theta_s=\frac1{1+s}\begin{pmatrix}\rho&0\\0&s\sigma\end{pmatrix},
 \qquad H_X=\begin{pmatrix}0&X\\X&0\end{pmatrix}.
\]
Solving the off-diagonal Sylvester equations yields
\begin{equation}\label{eq:qubitkernel}
 g_{\Theta_s}(H_X)=4(1+s)D_{f_s}(\rho\Vert\sigma).
\end{equation}
The same identity holds after either channel. Complete SLD comparison therefore compares every $D_{f_s}$.

For clarity, the precise positive integral needed here is
\begin{equation}\label{eq:ulogintegral}
 x\log x-(x-1)=\int_0^\infty
       \frac{(x-1)^2}{x+s}\,\frac{s}{(1+s)^2}\,ds.
\end{equation}
It follows by elementary integration, or by differentiating twice in $x$ and matching the value and first derivative at $x=1$. For states the affine term cancels, so applying the scalar spectral formula and Tonelli's theorem gives
\[
 D(A\Vert B)=\int_0^\infty D_{f_s}(A\Vert B)\frac{s}{(1+s)^2}\,ds.
\]
This includes the usual infinite support values. Indeed the scalar perspective
$h_s(a,b)=(a-b)^2/(a+sb)$, with $h_s(0,0)=0$, is continuous on the nonnegative quadrant. Functional calculus for the commuting positive operators $L_A,R_B$ shows that each $D_{f_s}$ is continuous on positive semidefinite pairs in fixed dimension. Common faithful regularization extends its comparison to boundary pairs, and the nonnegative integral then gives the extended-valued entropy comparison. This proves $\cSLD\Rightarrow\cRE$.

\subsection{A saturated reference pair}
An arbitrary entropy expansion contains an uncontrolled zeroth-order
channel difference. To remove it, let numerator and denominator have
the same system factor at the expansion point. Their relative entropy
then lives entirely in the reference and is independent of the channel.
We perturb only the denominator, through coherences between one centre
coordinate and several leaf coordinates.

Suppose $\mathcal P\cRE\mathcal Q$. Fix a faithful $\rho$ and Hermitian
$H$ on the input, including an arbitrary original reference. On the new
reference choose a centre $e_0$ and $N$ leaves, and set
\begin{equation}\label{eq:saturateddata}
 W=\diag(1,\lambda_1,\ldots,\lambda_N),\quad \lambda_k>0,
 \qquad \tau=vv^*,\quad L=e_0w^*+we_0^*,
\end{equation}
where $v,w$ are leaf-supported and $\norm v=1$. Let $Z=\Tr W$ and consider
\begin{equation}\label{eq:saturatedpath}
 \alpha=\rho\otimes\tau,\qquad
 \beta(\varepsilon)=\frac{\rho\otimes W+\varepsilon H\otimes L}{Z}.
\end{equation}
The denominator has trace one because $\Tr L=0$, and it is positive definite for sufficiently small $\abs\varepsilon$ of either sign.
The two auxiliary marginals at zero are deliberately different:
$\alpha_{\rm aux}=\tau$, whereas $\beta(0)_{\rm aux}=W/Z$.

For either channel let $A=\Phi(\rho)$ and $K=\Phi(H)$ on its effective support. At $\varepsilon=0$,
\[
 D(A\otimes\tau\Vert A\otimes W/Z)=D(\tau\Vert W/Z).
\]
Thus the source-minus-target entropy difference is nonnegative near zero and vanishes at zero. Its second derivative is nonnegative. Conjugating the auxiliary reference by $\diag(-1,1,\ldots,1)$ also shows that each entropy along the path is even.

\subsection{The denominator Hessian and realizable filters}
The leaf weights determine a finite rational function $F$. Its squared
modulus weights the Hessian kernels $(a_j+a_it)^{-1}$. If that weight
concentrates at $t=1$, the Hessian becomes precisely the SLD form.
The calculation below makes this spectral selection explicit.

For $B>0$ and Hermitian $Y$, the logarithm resolvent formula gives
\begin{equation}\label{eq:loghessian}
 -\left.\frac{d^2}{d\varepsilon^2}\log(B+\varepsilon Y)\right|_0
 =2\int_0^\infty(B+u)^{-1}Y(B+u)^{-1}Y(B+u)^{-1}\,du.
\end{equation}
Define the finite resolvent sum
\[
 F(t)=w^*(W_{\rm leaf}+tI)^{-1}v.
\]
In an eigenbasis of $A$, the two exterior resolvents in \eqref{eq:loghessian} act on leaves, and the middle resolvent acts on the centre. For the ordered system indices $(i,j)$ the contribution is
\[
 2\abs{K_{ij}}^2a_i\int_0^\infty
       \frac{\abs{F(u/a_i)/a_i}^2}{a_j+u}\,du.
\]
Substituting $u=a_it$ proves the exact identity
\begin{equation}\label{eq:entropyhessian}
 \left.\frac{d^2}{d\varepsilon^2}
 D\left(A\otimes\tau\middle\Vert
       \frac{A\otimes W+\varepsilon K\otimes L}{Z}\right)\right|_0
 =2\sum_{i,j}\abs{K_{ij}}^2
       \int_0^\infty\frac{\abs{F(t)}^2}{a_j+a_it}\,dt.
\end{equation}
The normalization contributes only $\log Z$ and does not affect the derivative. The integrals converge because $F$ is bounded at zero and $O(t^{-1})$ at infinity.

Every finite simple-resolvent sum $F(t)=\sum_k c_k/(t+\lambda_k)$ is realizable: take $v_k=N^{-1/2}$ and $w_k=\sqrt N\,\overline{c_k}$. Large but finite coefficients merely make the admissible interval of $\varepsilon$ smaller.

\begin{lemma}[Finite filters concentrating at one]\label{lem:filters}
For $m\geq1$ define $\lambda_j=1+j/m^3$ for $0\leq j\leq2m$ and
\[
 F_m(t)=\frac{t^m}{\prod_{j=0}^{2m}(t+\lambda_j)},\qquad
 I_m=\int_0^\infty F_m(t)^2\,dt.
\]
These functions are realizable finite resolvent sums with rational poles and coefficients, and for $a,b>0$,
\begin{equation}\label{eq:filterlimit}
 \frac1{I_m}\int_0^\infty\frac{F_m(t)^2}{b+at}\,dt
 \longrightarrow\frac1{a+b}.
\end{equation}
\end{lemma}
\begin{proof}
Partial fractions give
\[
 F_m(t)=\sum_{j=0}^{2m}\frac{c_j}{t+\lambda_j},\qquad
 c_j=\frac{(-\lambda_j)^m}{\prod_{k\ne j}(\lambda_k-\lambda_j)}\in\Q.
\]
Put $f_m(t)=t^m/(1+t)^{2m+1}$. Since $\log(1+x)\leq x$,
\[
 \exp(-2/m-1/m^2)\leq F_m(t)/f_m(t)\leq1\quad(t>0).
\]
The concentration mechanism is visible already in $f_m$: the factor
$[t/(1+t)^2]^m$ has its unique maximum at $t=1$. The nearby distinct
poles make the filter a finite sum of realizable resolvents without
changing that concentration.
The normalized density proportional to $f_m^2$ is beta-prime with parameters $(2m+1,2m+1)$. Direct beta-integral evaluation gives its mean $(2m+1)/(2m)$ and variance
\[
 \frac{(2m+1)(4m+1)}{(2m-1)(2m)^2}.
\]
It therefore converges in probability to one. The displayed multiplicative bounds show that the normalized $F_m^2$ densities differ from these densities by a total-variation error tending to zero. Applying this to the bounded continuous function $(b+at)^{-1}$ proves \eqref{eq:filterlimit}.
\end{proof}

Apply the entropy hypothesis to \eqref{eq:saturatedpath} with each $F_m$. The difference of \eqref{eq:entropyhessian} is nonnegative. Divide by $I_m$ and take the limit, using the finitely many output eigenvalues. The result is exactly
$g_{\mathcal P(\rho)}(\mathcal P(H))\geq g_{\mathcal Q(\rho)}(\mathcal Q(H))$.
The original reference was arbitrary, proving $\cRE\Rightarrow\cSLD$. Every auxiliary reference used has finite dimension $2m+2$. If one assumes entropy comparison only for faithful numerators, replace $\tau$ by $(1-\zeta)\tau+\zeta I/(N+1)$ and pass to $\zeta\downarrow0$; saturation persists and the Hessian is linear and continuous in the numerator.

\section{Why the environment reverses the order}\label{sec:complements}
A Stinespring isometry loses no information; loss occurs only when
one output is discarded. Purification geometry measures that loss by
the freedom to change the discarded system without changing the
receiver's state. For the SLD metric, the resulting least-squares
identity turns an input score perturbation into a phase perturbation
at the environment, as in the metrological work of Faist et al.~\cite{faist}.

There is a subtle comparison issue. To subtract the identities for two
channels, their dual experiments must be identical. Choosing a different
purifier after each channel would not establish an order. We construct
the dual state and tangent before either channel is applied. The original
reference becomes part of the system being purified, while the purifier
becomes the new reference. This exchange is why complete comparison is
the natural hypothesis.

\subsection{A common dual experiment}
For $\rho>0$ define
\[
 \Om_\rho(H)=\frac{\rho H+H\rho}{2},\qquad
 g_\rho(X)=\Tr\bigl[X\Om_\rho^{-1}(X)\bigr].
\]
At a possibly singular positive matrix $A$, use the supported extension
\begin{equation}\label{eq:singular}
 g_A(B)=\sum_{i,j:a_i+a_j>0}\frac{2\abs{B_{ij}}^2}{a_i+a_j},
\end{equation}
provided the kernel-to-kernel block of $B$ is zero; otherwise set $g_A(B)=+\infty$.
Support-to-kernel entries are retained.

\begin{lemma}[Purification identity]\label{lem:dualityidentity}
Let $\Phi:A\to B$ have genuine complement $\Phi^c:A\to E$. Let $\rho_{RA}>0$, $X_{RA}=X_{RA}^*$ and $\Tr X=0$. Set $H=\Om_\rho^{-1}(X)$ and choose a purification $|\psi\rangle_{RAF}$ of $\rho$, where $F$ is a copy of $RA$. Define
\begin{align*}
 |\psi(u)\rangle&=(e^{iuH/2}\otimes I_F)|\psi\rangle,\\
 \Gamma&=\Tr_R|\psi\rangle\langle\psi|,\qquad
 \xi=\frac{i}{2}\Tr_R[H\otimes I_F,|\psi\rangle\langle\psi|].
\end{align*}
The pair $(\Gamma,\xi)$ is the same for every channel $\Phi$ on $A$, and
\begin{equation}\label{eq:dualidentity}
 g_{\Phi_R(\rho)}(\Phi_R(X))
   =g_\rho(X)-g_{\Phi^c_F(\Gamma)}(\Phi^c_F(\xi)).
\end{equation}
Here $\Phi_R=\Phi\otimes\id_R$ and $\Phi^c_F=\Phi^c\otimes\id_F$.
\end{lemma}
\begin{proof}
Let $V:A\to BE$ be the isometry, and put
\[
 |\Psi\rangle=(I_R\otimes V\otimes I_F)|\psi\rangle,
 \qquad
 |\dot\Psi\rangle=(I_R\otimes V\otimes I_F)(H\otimes I_F)|\psi\rangle/2.
\]
The real score flow has output tangent $\Phi_R(X)$, and
\[
 4\norm{\dot\Psi}^2=\Tr(\rho H^2)=g_\rho(X),\qquad
 \langle\Psi|\dot\Psi\rangle=\Tr(\rho H)/2=0.
\]
For the partition $RB:EF$, set
\[
 A_0=\Tr_{RB}|\Psi\rangle\langle\Psi|=\Phi^c_F(\Gamma),\qquad
 B_0=i\Tr_{RB}(|\dot\Psi\rangle\langle\Psi|-|\Psi\rangle\langle\dot\Psi|)
       =\Phi^c_F(\xi).
\]
The horizontal-purification variational formula for the SLD metric gives
\begin{equation}\label{eq:horizontal}
 g_{\Phi_R(\rho)}(\Phi_R(X))
   =\min_{J=J^*}4\norm{\dot\Psi-i(I_{RB}\otimes J)\Psi}^2.
\end{equation}
Here is a direct justification of this standard factor-four relation. Write a purification as a coefficient matrix $P$ with $PP^*=\sigma$, where $\sigma=\Phi_R(\rho)$ is faithful on its effective support. A tangent matrix $Q$ satisfies $QP^*+PQ^*=Y$, the prescribed output derivative. With $H_\sigma=\Om_\sigma^{-1}(Y)$, the particular tangent $Q_0=H_\sigma P/2$ satisfies that constraint. For every difference $K$ with $KP^*+PK^*=0$,
\[
 \operatorname{Re}\Tr(Q_0^*K)
   =\tfrac14\Tr\bigl[H_\sigma(KP^*+PK^*)\bigr]=0.
\]
Thus $Q_0$ minimizes the squared norm and $4\norm{Q_0}^2=g_\sigma(Y)$. In a Schmidt basis $P=[\sqrt\sigma\ \ 0]$, every such $K$ has the form $iPJ$ with $J$ Hermitian: the first block follows from $\sigma^{-1/2}K_1$ being anti-Hermitian, and the second block fixes an arbitrary off-diagonal block of $J$. This proves \eqref{eq:horizontal} with the actual purifier, including redundant dimensions. Expanding its right side gives
\[
 g_\rho(X)+4\Tr(A_0J^2)+4\Tr(B_0J).
\]
The normal equation is $\Om_{A_0}(J)=-B_0/2$. Completing the square on support pairs therefore gives $g_\rho(X)-g_{A_0}(B_0)$, as asserted. Components of $J$ wholly inside $\ker A_0$ do not affect the value.

The original output $\Phi_R(\rho)$ is faithful on the fixed effective support of $\Phi_R(I)$, so its real score flow has constant support. Although $\Gamma$ may be singular, $\Gamma(u)=\Tr_R|\psi(u)\rangle\langle\psi(u)|$ has constant rank: its nonzero spectrum is the spectrum of the faithful original-$R$ marginal. Similarly, $\Phi^c_F(\Gamma(u))$ has the nonzero spectrum of $\Phi_R(e^{iuH/2}\rho e^{-iuH/2})$, which has fixed rank. Thus the phase tangent has zero kernel-to-kernel block, and the supported quadratic form in \eqref{eq:singular} is finite.
\end{proof}

\begin{theorem}[Complement reversal]\label{lem:antidual}\label{thm:complement-reversal}
For genuine complements,
\begin{equation}\label{eq:antisld}
 \Phi\cSLD\Psi\quad\Longleftrightarrow\quad\Psi^c\cSLD\Phi^c.
\end{equation}
By Theorem~\ref{thm:information-orders}, the same statement holds for each equivalent order, in particular with $\cRE$ in place of $\cSLD$.
\end{theorem}
\begin{proof}
To extend a faithful-input SLD inequality to a dual pair from Lemma~\ref{lem:dualityidentity}, take
\[
 \Gamma_\varepsilon=(1-\varepsilon)\Gamma+\varepsilon I_{AF}/\dim(AF),
 \qquad \xi_\varepsilon=(1-\varepsilon)\xi.
\]
Compress each output to its fixed effective support. Spectral perturbation in \eqref{eq:singular}, equivalently the inverse-Jordan quadratic variational formula, yields
\[
 g_{\Lambda(\Gamma_\varepsilon)}(\Lambda(\xi_\varepsilon))
       \longrightarrow g_{\Lambda(\Gamma)}(\Lambda(\xi)).
\]
The absent kernel-to-kernel tangent block prevents a divergent term; support-to-kernel terms retain denominators tending to a positive eigenvalue. Hence complete-order inequalities pass to this supported limit.

Assume $\Phi\cSLD\Psi$. Apply \eqref{eq:dualidentity} to the channels $\Phi^c,\Psi^c$ on an arbitrary faithful primal pair $(\rho,X)$. Their double complements are $\Phi,\Psi$ up to output isometries. The common dual pair and the extended assumption give
\[
 g_{\Phi^c_R(\rho)}(\Phi^c_R(X))
 =g_\rho(X)-g_{\Phi_F(\Gamma)}(\Phi_F(\xi))
 \le g_\rho(X)-g_{\Psi_F(\Gamma)}(\Psi_F(\xi))
 =g_{\Psi^c_R(\rho)}(\Psi^c_R(X)).
\]
This proves the forward implication on all primal pairs; surjectivity of the dual construction is unnecessary. Applying the same implication again to $\Psi^c,\Phi^c$ proves the reverse. Output isometries preserve the quadratic forms. Finally use Theorem~\ref{thm:information-orders} on both sides to obtain the Umegaki version.
\end{proof}

The original reference $R$ and the dual purifier $F$ are different systems. No state-dependent polar unitary is identified between different baselines. The dual identity concerns the SLD quadratic form, and is not an identity for the Petz order-two or right-logarithmic-derivative endpoint.

\section{From a nonlocal game to a gapped polynomial}\label{sec:game-reduction}
The local description of the order is now useful in a different way:
it tells us which operator expressions a measurement can test. After
vectorization, a Sylvester operator is a sum of left and right actions.
This resembles the two players of a nonlocal game, but each accessible
letter mixes both actions with the same, generally unequal weights.
We must recover the players from these mixtures, rather than insert
arbitrary game observables by assumption.

We first describe the accessible domain. The Pauli anchor identifies
its balanced Bell sector; smoothing then recovers local measurements
near that sector. The result is one polynomial whose sign detects the
game value and whose coefficients are computable from the game table.

\paragraph{Notation and dependencies.}
The following guide collects the operators introduced in the reduction.
Here $R,S$ denote positive baseline matrices; in particular, $R$ no
longer labels a reference system. All letters in an instance share these
same baselines.
\begin{center}
\begingroup
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{0.24\linewidth}p{0.73\linewidth}@{}}
\hline
Symbols & Role in the construction\\
\hline
$R,S;\ B_A,D,Z_A$ &
$R,S$ are faithful, possibly unnormalized physical--reference baselines.
$B_A$ is the vectorized Sylvester denominator for effect $A$;
$D=B_I$ and $Z_A=D^{-1/2}B_AD^{-1/2}$ normalize it
\eqref{eq:BA}.\\
$p,q,j$ &
The two weight operators and their imbalance:
$p^2+q^2=I$, $j=p^2-q^2$. The anchor controls their imbalance on
the tested vector \eqref{eq:weights}.\\
$x_i,y_i;\ a_g,b_g$ &
Oppositely oriented local Pauli representations and local payload
effects, with $i\in\{X,Y,Z\}$ and $g=(x,a)$ a question--answer label
\eqref{eq:actualT}.\\
$T_i,T_{i,g};\ P_g,Q_g$ &
Accessible weighted mixtures of the Pauli and payload operators;
$P_g,Q_g$ extract the two players' payloads and equal $a_g,b_g$ in
the honest balanced model \eqref{eq:centered}, \eqref{eq:extractors}.\\
$\Delta;\ E_{\rm op},H_{\rm op};\ F$ &
Anchor defect; anchor and question-normalization penalties; penalized
game polynomial \eqref{eq:penalties}--\eqref{eq:Fpoly}.
Here $F$ is unrelated to the reference filter of
Section~\ref{sec:entropy}.\\
$p(Z),K(R,S)$ &
The same game polynomial in the letters $Z_A$, then its inverse
Sylvester kernel \eqref{eq:Kcompiler}. The polynomial $p(Z)$ is
distinct from the weight operator $p$.\\
$\Gamma_{\bar R},\mathcal C;\ (G_h)$ &
Fisher difference on the selected cross-block tangent space;
additional block-diagonal measurements extend its sign to all
inputs and tangents (Sections~\ref{sec:realization}--\ref{sec:completion}).\\
\hline
\end{tabular}
\endgroup
\end{center}
Lemma~\ref{lem:anchor} and local smoothing lead to the gapped polynomial
of Proposition~\ref{prop:gamepoly}. Lemma~\ref{lem:compiler} converts its
gap into a kernel gap, and Proposition~\ref{prop:completion} converts
that gap into complete SLD dominance; a strict finite negative witness
survives both conversions. Theorem~\ref{thm:information-orders} then
transfers the undecidability to the equivalent entropy orders.
Complement reversal (Theorem~\ref{thm:complement-reversal}) is independent
of this reduction. Fixed-error inapproximability additionally needs the
dimension-independent witness margin of Section~\ref{sec:ME},
Lemma~\ref{lem:uniformentropy}, and the additivity in
Proposition~\ref{prop:defect-additivity}.

\paragraph{The external game theorem.}
From a Turing machine and its input one can effectively construct a
finite rational two-player game $G$ such that
\[
\begin{array}{ll}
\text{halting:}&G\text{ has a finite-dimensional perfect PCC strategy},\\
\text{nonhalting:}&\omega^*(G)\leq\tfrac12.
\end{array}
\]
Here $\omega^*$ is the supremum over finite-dimensional tensor-product
strategies. This is Theorem~12.6 of Ji et al.~\cite{mip}, arXiv v3,
printed p.~172. A PCC strategy is projective and consistent: every answer
projector $M$ in either player's family satisfies
$(M\otimes I)\psi=(I\otimes M)\psi$; its additional question-wise
commutation property is not needed here. The finite verifier can be
expanded to a rational game table. Efficiency of this expansion or of
our subsequent reduction is not asserted. For exact-order hardness only
a strategy scoring above $7/8$ is needed. Perfect consistency is used
later to obtain a margin independent of the unknown strategy dimension.

\subsection{The accessible tensor--Jordan domain}\label{sec:domain}
Fix physical dimension $h$. For a Hermitian physical effect $A$ and $R>0$ on $\C^h\otimes\C^n$, write
\[
 \Aout A R=\Tr_h[(A\otimes I_n)R].
\]
For $S>0$ on $\C^h\otimes\C^m$ define, in a fixed tensor-vectorization convention,
\begin{equation}\label{eq:BA}
 B_A(R,S)=\Aout A R\otimes I_m+I_n\otimes(\Aout A S)^{\mathsf T},
 \quad D=B_I(R,S),\quad Z_A=D^{-1/2}B_AD^{-1/2}.
\end{equation}
The baselines $R,S$ need not have trace one; we normalize the final
metric witness using homogeneity. The transpose is on the second
reference output. A fixed tensor-factor
swap turns this convention into column vectorization of
\eqref{eq:sylvester}. If $\alpha I\leq A\leq(1-\alpha)I$, then
\begin{equation}\label{eq:denbounds}
 \alpha I\leq Z_A\leq(1-\alpha)I,\qquad B_{I-A}=D-B_A.
\end{equation}
All effects in a tuple use the \emph{same} $R,S,D$. The shared two-factor form is a constraint, not a notational convenience. A proof on arbitrary unrelated operator tuples would not settle the comparison needed here.

\subsubsection{The physical Pauli and payload algebra}
Pad the game to $M$ questions and $K$ outcomes on each side. Zero-probability questions and duplicated outcomes preserve its value. Put $N=MK$, $h=2N$, and let $e_g$, $g=(x,a)$, be the minimal projections of $\C^N$. Inside $M_h$ use $M_2\otimes\C^N$. With the usual Pauli matrices $\sigma_X,\sigma_Y,\sigma_Z$ and $\tau=1/2$, take
\begin{equation}\label{eq:physicaleffects}
 A_i=\frac{I+\tau\sigma_i\otimes I}{2},\qquad
 A_{i,g}=\frac{I+\tau\sigma_i\otimes e_g}{2}.
\end{equation}
These rational complex effects and their complements lie between $I/4$ and $3I/4$. Define centered contractions
\begin{equation}\label{eq:centered}
 T_i=(2Z_{A_i}-I)/\tau,\qquad
 T_{i,g}=(2Z_{A_{i,g}}-I)/\tau.
\end{equation}
They are selfadjoint contractions by positivity of the normalized maps.

Put $W=\Tr_hR$, $V=(\Tr_hS)^{\mathsf T}$, and on the two reference factors set
\begin{equation}\label{eq:weights}
 r=W\otimes I,\quad s=I\otimes V,\quad
 p=r^{1/2}(r+s)^{-1/2},\quad q=s^{1/2}(r+s)^{-1/2},\quad
 j=(r-s)(r+s)^{-1}.
\end{equation}
The Choi correspondence provides UCP maps of the physical algebra. Explicitly, the left map is
$B\mapsto W^{-1/2}\Tr_h[(B^{\mathsf T}\otimes I)R]W^{-1/2}$;
the right map is $B\mapsto V^{-1/2}(\Tr_h[(B\otimes I)S])^{\mathsf T}V^{-1/2}$.
Both are completely positive and unital. The left Pauli orientation is therefore transposed and the right orientation is not.

After common local Stinespring dilations of the \emph{entire} algebra, write the exact opposite Pauli representations as $x_i,y_i$, and the local payload projections as $a_g,b_g$. They commute with their respective Pauli representations and form global POVMs. The normalized variables have the form
\begin{equation}\label{eq:actualT}
 T_i=px_ip+qy_iq,\qquad
 T_{i,g}=px_ia_gp+qy_ib_gq.
\end{equation}
For general UCP compressions this formula is used through the positive-weight dilation limit proved below. It is not a claim that arbitrary decomposable compressions satisfy the same tensor-local relations.

\subsubsection{Honest finite strategy realization}
Given local question-wise POVMs $M_{a|x}$ and $N_{b|y}$, set
$a_{x,a}=M_{a|x}/M$, $b_{y,b}=N_{b|y}/M$. Define UCP maps on $\bigoplus_{g=1}^N M_2$ by
\[
 \Phi_A((Z_g)_g)=\sum_gZ_g\otimes a_g,\qquad
 \Phi_B((Z_g)_g)=\sum_gZ_g\otimes b_g.
\]
Their Choi baselines have identity reference marginals. Thus $p=q=I/\sqrt2$ and
\begin{equation}\label{eq:honestT}
 T_i=(x_i+y_i)/2,\qquad T_{i,g}=(x_ia_g+y_ib_g)/2,
 \quad x_i=\sigma_i^{\mathsf T},\quad y_i=\sigma_i,
\end{equation}
with the strategy-space tensor factors understood. The baselines may be singular, but $D=2I$ remains invertible. These honest models belong to the positive semidefinite closure of the domain. Strict negativity will later be preserved by an explicit faithful perturbation.

\subsection{The Pauli anchor: recovering two local systems}\label{sec:anchor}
The three Pauli directions distinguish a genuine two-player mixture
from a one-sided representation. In the balanced model the opposite
Pauli actions agree on a Bell vector. Their averages square to the
identity on that vector, yet their commutators annihilate it. Both tests
are needed. With scalar weights $0\leq t\leq1$, take
$|\Phi_2\rangle=(|00\rangle+|11\rangle)/\sqrt2$. Then
\[
 T_i=t x_i+(1-t)y_i,\qquad
 [T_i,T_j]|\Phi_2\rangle=2\mathrm i(1-2t)y_k|\Phi_2\rangle
 \quad((i,j,k)\text{ cyclic}).
\]
The involution tests alone pass on $|\Phi_2\rangle$ for every $t$; the
commutator tests force $t=1/2$. The anchor below makes the same conclusion
robust for operator-valued weights that need not commute with their local
Pauli actions. Crucially, its constants do not depend on a smallest
marginal eigenvalue.

For exact opposite Pauli representations in \eqref{eq:actualT} and any vector $v$, set
\begin{align}
 e_i(v)&=\ip v{(I-T_i^2)v},&e(v)&=\sum_i e_i(v),\notag\\
 c(v)&=\sum_{(i,j)\text{ cyclic}}\norm{[T_i,T_j]v}^2,&
 \delta(v)&=e(v)+c(v).
\label{eq:delta}
\end{align}
Let $P=|\Phi_2\rangle\langle\Phi_2|\otimes I$ be the Bell projector for the two opposite Pauli representations, and $Q=I-P$.

\begin{lemma}[Anchor rigidity]\label{lem:anchor}
For every vector $v$,
\begin{equation}\label{eq:anchorbound}
 \norm{Qv}^2\leq10\delta(v),\qquad
 \norm{jv}^2\leq10\delta(v),\qquad
 \norm{(p-2^{-1/2})v}^2,\norm{(q-2^{-1/2})v}^2\leq5\delta(v).
\end{equation}
Also
\begin{equation}\label{eq:anchoraction}
 \norm{T_iv-x_iv}\leq7\sqrt{\delta(v)},\qquad
 \norm{jT_iv}\leq2\sqrt{\delta(v)}.
\end{equation}
The same estimates hold for arbitrary UCP maps after fixed common local Stinespring isometries, independently of dimensions and marginal condition numbers.
\end{lemma}

The proof uses an inverse-root change of variables to compare two
weighted Pauli vectors. Its multiplier is a contraction even when a
marginal is nearly singular. The Pauli algebra then forces both vectors
into the same Bell sector and forces their weights to agree. This avoids
the condition-number loss that a direct inversion would introduce.
Appendix~\ref{app:anchor-proof} gives the full estimates, including the
passage from representations to UCP maps.

\subsubsection{Transport of words and a single payload}
Define honest balanced anchors $K_i=(x_i+y_i)/2$. On a Bell vector,
$K_iPv=x_iPv$ and $K_i x_jPv=\delta_{ij}Pv$.
The commutator and anticommutator residual bounds imply, for $i\ne j$,
\[
 \norm{T_iT_jv}\leq\frac{\norm{[T_i,T_j]v}+\sqrt{e_i(v)}+\sqrt{e_j(v)}}2
 \leq\sqrt{\delta(v)}.
\]
For $i=j$, $\norm{(T_i^2-I)v}\leq\sqrt{e_i(v)}$.
Reduce pairs from the right in a word $w$ of length $d$. Each replacement costs at most $\sqrt{\delta(v)}$, and all unreduced prefixes are contractions. The corresponding $K$ word makes exactly the same reductions on $Pv$. Consequently
\begin{equation}\label{eq:wordaction}
 \norm{T_wv-K_wPv}
 \leq\bigl(\lfloor d/2\rfloor+\sqrt{10}+7\mathbf1_{d\text{ odd}}\bigr)\sqrt{\delta(v)}.
\end{equation}
The same reductions and \eqref{eq:anchoraction} give
\begin{equation}\label{eq:wordbalance}
 \norm{jT_wv}\leq b_d\sqrt{\delta(v)},\qquad
 b_d=\lfloor d/2\rfloor+\sqrt{10}+2.
\end{equation}

Fix a local payload effect $a_g,b_g$, and put $K_{H,g}=(x_Ha_g+y_Hb_g)/2$. Moving the outside $p,q$ factors to the bra in
$\ip{T_uw}{T_{H,g}T_tv}$, replacing them by $1/\sqrt2$ using \eqref{eq:wordbalance}, and then using \eqref{eq:wordaction}, proves, for $|u|,|t|\leq d$,
\begin{align}\label{eq:weakraw}
 &\abs{\ip{T_uw}{T_{H,g}T_tv}-\ip{K_uPw}{K_{H,g}K_tPv}}\notag\\
 &\hspace{12pt}\leq C_d\bigl(\norm w\sqrt{\delta(v)}+\norm v\sqrt{\delta(w)}\bigr),\qquad
 C_d=\sqrt2b_d+\lfloor d/2\rfloor+\sqrt{10}+7.
\end{align}
This proof uses only local contractions and tested word actions.

Choose cyclic indices $(K,L,H)=(X,Y,Z)$ and define Hermitian extractors
\begin{align}\label{eq:extractors}
 L_H&=T_H+\mathrm i[T_K,T_L],&R_H&=T_H-\mathrm i[T_K,T_L],\notag\\
 U_g&=T_{H,g}+\mathrm i[T_K,T_{L,g}],&V_g&=T_{H,g}-\mathrm i[T_K,T_{L,g}],\notag\\
 P_g&=(L_HU_g+U_gL_H)/2,&Q_g&=(R_HV_g+V_gR_H)/2.
\end{align}
They have degree at most four, operator norm at most nine, and monomial coefficient absolute sum at most nine. Every monomial has exactly one raw payload occurrence. In the honest balanced model, opposite chirality gives
$L_H=x_H$, $R_H=y_H$, $U_g=x_Ha_g$, $V_g=y_Hb_g$, so $P_g=a_g$, $Q_g=b_g$ as operators.

Since $a_g,b_g$ commute with the Bell projector, \eqref{eq:weakraw} removes the Bell projections at an extra cost at most $\sqrt{10}\norm w\sqrt{\delta(v)}$. Using $d=3$ and $9C_3+\sqrt{10}<200$ gives
\begin{equation}\label{eq:weakpayload}
 \abs{\ip w{(P_g-a_g)v}}
 \leq200\bigl(\norm w\sqrt{\delta(v)}+\norm v\sqrt{\delta(w)}\bigr),
\end{equation}
and the same estimate for $Q_g-b_g$. This is initially a weak matrix-element estimate, not yet an action-norm estimate.

\subsection{From approximate payloads to a valid strategy}\label{sec:smoothing}
The anchor has located the two players, but has not yet produced a
strategy. The extracted $P_g,Q_g$ are polynomials, not positive
measurement effects, and~\eqref{eq:weakpayload} controls a matrix element
only when both test vectors have low anchor energy. Taking a supremum
over arbitrary test vectors would therefore be invalid.

We smooth the test vector first. The smoothing must also preserve
locality: projecting onto a global low-energy subspace could entangle
the players' operations. A positive contraction that is an average of
product unitaries solves both problems. Its powers suppress high-energy
test vectors, while averaging conjugates of the local payloads gives
genuine local POVMs. Only the root and its finitely many payload
descendants need to have small anchor energy.

\subsubsection{A smoothing contraction from local unitaries}
The balance operator measures the mismatch between the two marginal
weights. A Gaussian function of their logarithmic ratio suppresses that
mismatch. Its Fourier representation is useful for a different reason:
each Fourier component acts locally on the two players. Averaging these
local changes therefore smooths the extracted operators while preserving
the tensor-product form of a strategy.

For strictly positive exact-representation weights define
\begin{equation}\label{eq:smoother}
 \Lambda=\log r-\log s,\quad G=e^{-\Lambda^2/2},\quad x_0=I,
 \qquad M_0=\frac{P+\sum_{i=0,X,Y,Z}x_iGx_i}{5}.
\end{equation}
It is a positive contraction and an average of product-local unitaries. To see the latter, $P=(I+\sum_ix_iy_i)/4$ is such an average, and the Gaussian Fourier identity expresses $G$ as the average of $r^{\mathrm it}s^{-\mathrm it}$ with a standard normal parameter $t$. Conjugating by $x_i$ preserves the property. Hence for every integer $n\geq1$,
\begin{equation}\label{eq:localaverage}
 M_0^n=\mathbb E_\omega[U_\omega\otimes V_\omega]
\end{equation}
for local unitaries on the two finite spaces. This average is an analytic existence device; it is not part of the symbolic output.

Set
\[
 E_M(v)=\ip v{(I-M_0)v},\qquad
 E_0(v)=\norm{Qv}^2+\sum_{i=0,X,Y,Z}\norm{jx_iv}^2.
\]
Since $j=\tanh(\Lambda/2)$, the scalar bounds
\[
 \tanh^2(t/2)\leq1-e^{-t^2/2}\leq8\tanh^2(t/2)
\]
imply
\begin{equation}\label{eq:EME0}
 E_0(v)/5\leq E_M(v)\leq8E_0(v)/5.
\end{equation}
For the lower scalar bound use $\cosh(t/2)\leq e^{t^2/8}$; for the upper use $\tanh(|t|/2)\geq |t|/4$ when $|t|\leq1$ and $\tanh(1/2)^2>1/5$ otherwise.

\begin{lemma}[Energy comparison]\label{lem:energy}
Uniformly over all the exact-representation instances,
\begin{equation}\label{eq:energycomparison}
 E_M(v)\leq421\delta(v),\qquad \delta(v)\leq3000E_M(v).
\end{equation}
Therefore
\begin{equation}\label{eq:smoothbounds}
 \delta(M_0^nw)\leq\frac{3000}{2n+1}\norm w^2,\qquad
 \norm{v-M_0^nv}\leq\sqrt{nE_M(v)}.
\end{equation}
\end{lemma}

The equivalence of energies is proved in
Appendix~\ref{app:smoothing-proof}. The decay in~\eqref{eq:smoothbounds}
is ordinary spectral filtering: for $0\leq t\leq1$,
$t^{2n}(1-t)\leq(2n+1)^{-1}$ and
$(1-t^n)^2\leq n(1-t)$. Thus smoothing makes arbitrary test vectors
good and changes an already good vector only slightly.

\subsubsection{From weak transport to local action transport}
Use the same averaging \eqref{eq:localaverage} for every payload on its party:
\begin{equation}\label{eq:roundedpayload}
 a_g^{(n)}=\mathbb E_\omega U_\omega a_gU_\omega^*,\qquad
 b_g^{(n)}=\mathbb E_\omega V_\omega b_gV_\omega^*.
\end{equation}
These are local positive contractions and each family sums to the identity.
Applying \eqref{eq:weakpayload} with $w$ replaced by $M_0^nw$ and using \eqref{eq:smoothbounds} gives by duality
\[
 \norm{M_0^n(P_g-a_g)v}
 \leq200\sqrt{\delta(v)}+200\sqrt{3000/(2n+1)}\norm v.
\]
Also the exact average identity
\[
 \mathbb E_\omega\norm{(U_\omega\otimes V_\omega)v-v}^2
 =2\ip v{(I-M_0^n)v}\leq2nE_M(v)
\]
shows
$\norm{M_0^na_gv-a_g^{(n)}v}\leq\sqrt{2nE_M(v)}$.
Combining with \eqref{eq:smoothbounds} on $P_gv$ proves
\begin{align}\label{eq:actiontransport}
 \norm{P_gv-a_g^{(n)}v}\leq{}&\sqrt{421n\delta(P_gv)}+\sqrt{842n\delta(v)}\notag\\
 &+200\sqrt{\delta(v)}+200\sqrt{3000/(2n+1)}\norm v.
\end{align}
The same estimate holds for $Q_g,b_g^{(n)}$.
For a unit root $z$ let
\begin{equation}\label{eq:Eenergy}
 E(z)=\delta(z)+\sum_g\delta(P_gz)+\sum_g\delta(Q_gz).
\end{equation}
For every $n\geq1$, each action error in \eqref{eq:actiontransport} is at most
\begin{equation}\label{eq:kappa}
 \kappa_n=C_s\bigl(\sqrt n\sqrt{E(z)}+n^{-1/2}\bigr),\qquad C_s=12000.
\end{equation}
This follows directly by bounding the four coefficients in \eqref{eq:actiontransport}; it requires no small-energy assumption.

\subsubsection{Question normalization without an invertibility assumption}
Although $a_g^{(n)}$ form a global POVM, the scaled effects $M a_{x,a}^{(n)}$ need not sum to $I$ for each question. Put
\[
 C_x=\sum_aMa_{x,a}^{(n)},\qquad D_y=\sum_bMb_{y,b}^{(n)}.
\]
They satisfy $0\leq C_x,D_y\leq MI$. Their square-root measurement columns have norms at most $\sqrt M$.
For one such column $C$ with $C^*C=Q$, extend its polar partial isometry to an isometry $N$ by filling $\ker Q$ in one chosen outcome. This is possible within the same column space because all $\sqrt{E_a}$ annihilate $\ker Q$. Then
\[
 C=N\sqrt Q,\qquad \norm{(C-N)z}=\norm{(\sqrt Q-I)z}\leq\norm{(Q-I)z}.
\]
The POVM of $N$ has effects $Q^{-1/2}E_aQ^{-1/2}$ on $\supp Q$, with the kernel added to one outcome. It is a genuine local POVM even if $Q$ has a kernel.

Let $\tau_x=\norm{(C_x-I)z}$ and $\upsilon_y=\norm{(D_y-I)z}$. The difference of the joint unnormalized and normalized columns at questions $x,y$ has norm at most $\sqrt M\upsilon_y+\tau_x$. The first joint column has norm at most $M$ and the second is an isometry. For any diagonal payoff contraction, its expectation therefore changes by at most
$(M+1)(\sqrt M\upsilon_y+\tau_x)$.
Averaging with the game distribution $\pi$ and applying Cauchy--Schwarz gives a score error at most
\begin{equation}\label{eq:contextscore}
 C_3\sqrt{H_n},\qquad C_3=(M+1)^2,\qquad
 H_n=\sum_x\pi_A(x)\tau_x^2+\sum_y\pi_B(y)\upsilon_y^2.
\end{equation}
Here we used $(M+1)\sqrt{M+1}\leq C_3$. No scaled effect $Ma_g^{(n)}$ has been incorrectly treated as a contraction.

\subsubsection{Passage back to arbitrary UCP maps}
For original compressed maps, extend the weights by $\varepsilon I$
on the Stinespring complements as in Lemma~\ref{lem:anchor}. For every
$\varepsilon>0$, perform the smoothing and measurement rounding on those
finite enlarged spaces. The resulting strategy is valid and its score
is at most $\omega^*(G)$. Derive the scalar bound
\eqref{eq:gamesoundness} below at that positive $\varepsilon$, eliminating
its rounding errors in favor of the polynomial quantities $B,E,H$.
For a fixed original instance, these finitely many word expectations
and descendant energies converge as $\varepsilon\downarrow0$.
Passing only that scalar inequality to the limit proves it for the
original compressed maps. Convergence of the rounded measurements or
their normalization errors is unnecessary. The constants are independent
of $\varepsilon$ and of marginal conditioning; no compactness across
dimensions or uniform rate of this auxiliary limit is used.

\subsection{A game polynomial with a uniform gap}\label{sec:game}
We can now assemble the polynomial. It rewards the game score and
penalizes precisely the two ways an apparent strategy can be spurious:
failure of the anchor on the root or a payload descendant, and failure
of question-wise normalization. The rounding argument bounds the
possible gain from either defect by its square root; sufficiently large
quadratic penalties absorb that gain.

Let $G$ have rational question distribution $\pi$ and rational payoff $0\leq V(a,b|x,y)\leq1$. Define the positive polynomial
\[
 \Delta=\sum_i(I-T_i^2)+\sum_{(i,j)\text{ cyclic}}[T_i,T_j]^*[T_i,T_j].
\]
Its quadratic form is $\delta$. Define
\begin{align}\label{eq:penalties}
 E_{\rm op}&=\Delta+\sum_gP_g\Delta P_g+\sum_gQ_g\Delta Q_g,\notag\\
 H_{\rm op}&=\sum_x\left(M\sum_aP_{x,a}-I\right)^2
              +\sum_y\left(M\sum_bQ_{y,b}-I\right)^2,
\end{align}
and put $E(z)=\ip z{E_{\rm op}z}$, $H(z)=\ip z{H_{\rm op}z}$.
The first has degree at most twelve, the second at most eight. Both are positive on the actual domain. The Hermitian game-score polynomial is
\begin{equation}\label{eq:Bgame}
 B=M^2\sum_{x,y,a,b}\pi(x,y)V(a,b|x,y)
             \frac{P_{x,a}Q_{y,b}+Q_{y,b}P_{x,a}}2.
\end{equation}

In the honest model \eqref{eq:honestT}, on a Bell anchor tensored with any strategy vector, every extracted descendant keeps its Bell factor. Thus $E=H=0$, and $\ip z{Bz}$ is exactly the strategy's game score.

For an arbitrary actual instance and unit $z$, the two action approximations with error $\kappa_n$ and $\norm{P_g},\norm{Q_h}\leq9$ show
\[
 \abs{\ip{P_gz}{Q_hz}-\ip{a_g^{(n)}z}{b_h^{(n)}z}}\leq10\kappa_n.
\]
There are $K^2$ outcome pairs for each question pair. The discrepancy between \eqref{eq:Bgame} and the unnormalized local score is at most $10M^2K^2\kappa_n$.
Moreover Minkowski's inequality gives
\[
 \sqrt{H_n}\leq\sqrt H+\sqrt2MK\kappa_n\leq\sqrt H+2MK\kappa_n.
\]
Use \eqref{eq:contextscore} to normalize the questions. The resulting valid local strategy has score at most $\omega^*(G)$, so
\begin{equation}\label{eq:gamesoundness}
 \ip z{Bz}\leq\omega^*(G)+C_1C_s\sqrt n\sqrt E
                         +C_1C_s/\sqrt n+C_3\sqrt H,
 \quad C_1=10M^2K^2+2C_3MK.
\end{equation}
The preceding dilation argument proves this on every actual normalized domain instance.

\begin{proposition}[Promised gapped polynomial]\label{prop:gamepoly}
Given $r\in\Q$ and $\gamma\in\Q_{>0}$, one can effectively construct a rational Hermitian polynomial $F$ of degree at most twelve such that
\begin{enumerate}
\item If $\omega^*(G)\leq r-\gamma$, then $F(T)\geq(\gamma/2)I$ throughout the actual normalized tensor-Jordan domain.
\item If $\omega^*(G)>r+\gamma/2$, then $F$ has a strict negative finite-dimensional witness with faithful baselines.
\end{enumerate}
\end{proposition}
\begin{proof}
Choose
\begin{align*}
 s_0&=\max\{1,\lceil4C_1C_s/\gamma\rceil\},&n&=s_0^2,&C_2&=C_1C_ss_0,\\
 \lambda_E&=\lceil2C_2^2/\gamma\rceil,&
 \lambda_H&=\lceil2C_3^2/\gamma\rceil,
\end{align*}
and set
\begin{equation}\label{eq:Fpoly}
 F=rI-B+\lambda_EE_{\rm op}+\lambda_HH_{\rm op}.
\end{equation}
In the low-value case, \eqref{eq:gamesoundness} gives
\[
 \ip z{Fz}\geq3\gamma/4-C_2\sqrt E-C_3\sqrt H+\lambda_EE+\lambda_HH.
\]
Completing each scalar square costs at most $\gamma/8$, proving the gap.

In the high-value case choose a finite strategy scoring above $r+\gamma/2$; it exists by the definition of the supremum. Purify its state if necessary, keeping local spaces finite. Its honest Bell realization has $E=H=0$ and $\ip z{Fz}< -\gamma/2$.
To make the Choi baselines faithful, let their identity marginals be fixed and replace
\[
 R_0\mapsto R_\varepsilon=(1-\varepsilon)R_0+
                \varepsilon(I_h/h)\otimes I,
 \qquad S_0\mapsto S_\varepsilon=(1-\varepsilon)S_0+
                \varepsilon(I_h/h)\otimes I.
\]
Each physical raw Pauli or Pauli-payload observable is traceless. Thus every centered letter becomes exactly $T_\varepsilon=(1-\varepsilon)T_0$, while $D$ stays fixed. Expand $F=\sum_wc_wT_w$ and compute a rational $B_{\deg}\geq\sum_w|w|\abs{c_w}$. Telescoping products of contractions gives
$\norm{F(T_\varepsilon)-F(T_0)}\leq\varepsilon B_{\deg}$.
A rational
\[
 0<\varepsilon<\min\{1,\gamma/(4\max\{1,B_{\deg}\})\}
\]
preserves a margin below $-\gamma/4$ with faithful baselines. This choice does not require knowing the witness dimension. We do not claim faithful exact-zero anchor witnesses.
\end{proof}

Substitute \eqref{eq:centered} into $F$. The result is a rational Hermitian polynomial $p$ in the actual effects $Z_A$ from \eqref{eq:physicaleffects}, with the same positive gap and negative witness. This substitution is finite and purely symbolic.

\section{From polynomial positivity to channel order}\label{sec:measurement-reduction}
\subsection{Multiplication constraints as inverse Sylvester kernels}\label{sec:compiler}
The game polynomial has the right sign, but a Fisher test cannot
directly evaluate its products. Its available terms are inverse
Sylvester kernels. We replace each word by a vector variable and
enforce multiplication along a finite graph. The key is a completed
square built entirely from the available inverse kernels: its zero set
is one multiplication step. On the exact graph the objective is the
original polynomial; off the graph a finite penalty is sufficient
because the positive branch has a supplied gap.

We give the scalar-coefficient construction, which suffices here.
Matrix coefficients require only an untouched coefficient factor.
Suppose $\alpha I\leq A_j\leq(1-\alpha)I$, and let
\[
 p(Z)=\sum_wc_wZ_w,\qquad Z_{i_1\cdots i_k}=Z_{i_1}\cdots Z_{i_k},
 \qquad c_{\operatorname{rev}(w)}=\overline{c_w}.
\]
Given a positive rational gap $g$, we construct fixed rational Hermitian residues $H_0,H_j^+,H_j^-$ such that
\begin{equation}\label{eq:Kcompiler}
 K(R,S)=H_0\otimes D^{-1}+\sum_j\bigl(H_j^+\otimes B_{A_j}^{-1}
                                  +H_j^-\otimes B_{I-A_j}^{-1}\bigr)
\end{equation}
has a uniform gap whenever $p(Z)\geq gI$, and has a negative witness whenever $p$ does.

\subsubsection{An exact edge penalty}
For $B=B_{A_j}$ and $u=D^{1/2}x$, $w=D^{1/2}y$, define
\[
 Q_j(u,w)=\ip u{B^{-1}u}+\ip{w-u}{(D-B)^{-1}(w-u)}-\ip w{D^{-1}w}.
\]
Completing the square in the single Hermitian operator $Z=D^{-1/2}BD^{-1/2}$ gives
\begin{equation}\label{eq:edge}
 Q_j(u,w)=\ip{x-Zy}{[Z(I-Z)]^{-1}(x-Zy)},\qquad
 4\norm{x-Zy}^2\leq Q_j(u,w).
\end{equation}
The identity uses $Z^{-1}+(I-Z)^{-1}=[Z(I-Z)]^{-1}$ and involves no commutation of $B$ with $D$. Its zero set is exactly the desired edge recurrence $x=Zy$.

\subsubsection{Suffix nodes and explicit residues}
For example, the word $Z_1Z_2Z_3$ requires the chain
$z_\varnothing\mapsto z_3\mapsto z_{23}\mapsto z_{123}$,
with $z_{jw}=Z_jz_w$. Suffixes, rather than prefixes, put the
rightmost factor next to the root and preserve the order of a
noncommutative word.

Let $\mathcal W$ be the smallest suffix-closed set containing the empty word $\varnothing$ and every supported word of $p$. Write $N_w=|\mathcal W|$ and $L_w=\sum_{v\ne\varnothing}|v|$. Each nonempty node $v=jw$ has parent $w$ and the intended recurrence $z_v=Z_jz_w$. Suffix closure preserves the declared noncommutative word order.
Define a Hermitian node matrix $H_p$ by
\[
 (H_p)_{\varnothing,\varnothing}=c_\varnothing,\qquad
 (H_p)_{\varnothing,w}=c_w/2,\qquad
 (H_p)_{w,\varnothing}=\overline{c_w}/2\quad(w\ne\varnothing).
\]
Its quadratic form is
\[
 P(z)=c_\varnothing\norm{z_\varnothing}^2+\Rea\sum_{w\ne\varnothing}c_w\ip{z_\varnothing}{z_w}.
\]
On the exact graph it equals $\ip{z_\varnothing}{p(Z)z_\varnothing}$.
For standard node vectors $e_v$, and penalty $M_1\geq0$, set
\begin{align}\label{eq:residues}
 H_0&=H_p-M_1\sum_{v=jw}e_we_w^*,\notag\\
 H_j^+&=M_1\sum_{v=jw}e_ve_v^*,\qquad
 H_j^-=M_1\sum_{v=jw}(e_w-e_v)(e_w-e_v)^*.
\end{align}
With $U_v=D^{1/2}z_v$ the kernel form is exactly
\begin{equation}\label{eq:compilerform}
 \ip U{KU}=P(z)+M_1\sum_{v=jw}Q_j(U_v,U_w).
\end{equation}
All output residues are constant. No square root of a baseline is required in the algorithm; square roots occur only in this proof.

\begin{lemma}[Uniform compiler gap]\label{lem:compiler}
Choose rational $c'_w\geq|c_w|$, put $b=\sum_{w\ne\varnothing}|w|c'_w$, and set
\[
 M_1=b^2/(8g)+1/4,\qquad \eta=\frac{g}{4N_w+2gL_w}.
\]
If $p(Z)\geq gI$ on the actual domain, then
\begin{equation}\label{eq:compilergap}
 K(R,S)\geq\eta I\otimes D^{-1}
\end{equation}
on that domain. Any strict negative witness for $p$ transfers exactly to $K$ at the same baselines and reference sizes.
\end{lemma}
\begin{proof}
For arbitrary nodes let $a=\norm{z_\varnothing}$, $r_{jw}=z_{jw}-Z_jz_w$, and $t^2=\sum_{v\ne\varnothing}\norm{r_v}^2$. Expanding the recurrence along each path, using contractions, gives
\[
 \norm{z_v-Z_vz_\varnothing}\leq\sqrt{|v|}\,t,
 \qquad\sum_v\norm{z_v-Z_vz_\varnothing}^2\leq L_wt^2.
\]
Since the objective has only root-to-word terms,
\[
 \abs{P(z)-\ip{z_\varnothing}{p(Z)z_\varnothing}}\leq bat.
\]
By \eqref{eq:edge} and Young's inequality,
\[
 \ip U{KU}\geq ga^2-bat+4M_1t^2\geq(g/2)a^2+t^2.
\]
Also $\norm z^2\leq2N_wa^2+2L_wt^2$, which proves \eqref{eq:compilergap} with the displayed conservative $\eta$, including the constant-polynomial case.
If $\ip\xi{p(Z)\xi}<0$, set $z_v=Z_v\xi$ and $U_v=D^{1/2}z_v$. Every edge penalty is zero, so \eqref{eq:compilerform} equals the negative polynomial value exactly.
\end{proof}

All constants and residues are rational complex when the polynomial and effects are. Bounds such as $c'_w=|\Rea c_w|+|\operatorname{Im}c_w|$ suffice. There are at most $2g_0+1$ distinct denominators for $g_0$ input letters, each a fixed strictly positive physical effect, and
$N_w\leq1+\sum_{w\ne\varnothing,c_w\ne0}|w|$.
The positive gap is essential for this finite-penalty argument. Mere nonnegativity of $p$ is not being compiled by the assertion.

\subsection{Putting the kernels into measurement channels}\label{sec:realization}
To realize a kernel as a Fisher difference, its residues become
physical tangent coordinates and its denominators become measurement
outcomes. There are two constraints. Signed residues must be represented
without introducing irrational spectral coefficients, and Hermitian
tangents must retain both real and imaginary parts of a rectangular
kernel witness. A rational signed rank-one decomposition solves the
first; two conjugate quadratures solve the second.

Start with a finite rational Hermitian kernel
\begin{equation}\label{eq:generalK}
 K(R,S)=\sum_rH_r\otimes B_{A_r}(R,S)^{-1},\qquad A_r>0,
\end{equation}
and a supplied gap $K\geq\eta I\otimes B_I^{-1}$, or a strict negative witness. Let the residue dimension be $d$ and the denominator physical dimension be $p_0$. Choose $q_0$ with $p_0q_0\geq d$ and distinct physical matrix units
$P_\alpha=|a_\alpha\rangle\langle p_0+b_\alpha|$ in the upper-to-lower block. For $v\in\C^d$ set $V(v)=\sum_\alpha v_\alpha P_\alpha$.

\subsubsection{Rational signed rank one decomposition}
Every rational Hermitian $H_r$ has a finite decomposition
\begin{equation}\label{eq:signedrank}
 H_r=\sum_t c_t v_tv_t^*,\qquad c_t\in\Q\setminus\{0\},\quad v_t\in\Q(\mathrm i)^d.
\end{equation}
One elementary construction uses diagonal units and the vectors $e_j\pm e_k$, $e_j\pm\mathrm i e_k$: differences of their outer products span the real and imaginary off-diagonal Hermitian matrix units. Thus no irrational spectral square roots are needed.

For every signed term, make \emph{two} baseline outcomes with upper block $\lambda A_r/|c_t|$ and lower block
$\lambda\Tr(A_r)/(p_0|c_t|)\,I_{q_0}$. Choose a small positive rational $\lambda$ so that the sum of all upper blocks is strictly less than $I_{p_0}$, and add a common filler
\[
 D_0=\diag(A_0,[\Tr A_0/p_0]I_{q_0}),\qquad
 A_0=I_{p_0}-\sum_{t,\ell=1,2}\lambda A_{r(t)}/|c_t|>0.
\]
The baseline list $(D_i)$ is a strictly positive rational POVM. For term $t$ its two Hermitian off-diagonal numerators are
\[
 O_{t,1}=V(v_t)+V(v_t)^*,\qquad
 O_{t,2}=\mathrm iV(v_t)-\mathrm iV(v_t)^*.
\]
Put these numerators on the source side if $c_t>0$, on the target side if $c_t<0$, and put zero on the other side. The filler has zero numerator on both sides. Denote the resulting lists by $O_i^E,O_i^F$.

\subsubsection{Effective baselines and both quadratures}
For a faithful physically block-diagonal base $\bar R=\diag(R_0,T)$, let
\begin{equation}\label{eq:effective}
 R_{\rm eff}=R_0+(I_{p_0}/p_0)\otimes\Tr_{q_0}T,
 \qquad W=\Tr\nolimits_{p_0}R_{\rm eff}=\Tr\nolimits_{p_0+q_0}\bar R.
\end{equation}
The output of $D_i$ is exactly the corresponding scaled $\Aout{A_r}{R_{\rm eff}}$. Conversely every $R_{\rm eff}>0$ is realizable with both blocks faithful by taking $T=tI$ for sufficiently small $t>0$ and subtracting its contribution from $R_{\rm eff}$.

Write a physical cross tangent as
\[
 X=\sum_{\alpha=1}^d(P_\alpha\otimes Z_\alpha+P_\alpha^*\otimes Z_\alpha^*).
\]
For one term let $U_t=\sum_\alpha\overline{(v_t)_\alpha}Z_\alpha$. Its two outputs are $U_t+U_t^*$ and $\mathrm iU_t^*-\mathrm iU_t$, up to an immaterial overall sign for the second. Because $\Om^{-1}$ respects adjoints, their squared norms sum to
$4\ip{U_t}{\Om^{-1}(U_t)}$.
In particular the two quadratures eliminate extra conjugate cross terms for arbitrary tangents, not just for one-sided rectangular slices.
Define
\begin{equation}\label{eq:Gamma}
 \Gamma_{\bar R}(X)=\sum_i\left[
  g_{\bar R_i}(\Tr_H(O_i^EX))-g_{\bar R_i}(\Tr_H(O_i^FX))\right],
 \quad\bar R_i=\Tr_H(D_i\bar R).
\end{equation}
The precise normalization is
\begin{equation}\label{eq:GammaK}
 \Gamma_{\bar R}(X)=\frac8\lambda
       \ip{\vecop Z}{K(R_{\rm eff},R_{\rm eff})\vecop Z}.
\end{equation}
The factor eight is $4$ from the quadratures and $2$ from $\Om^{-1}=2\J^{-1}$; the coefficient $|c_t|/\lambda$ is absorbed by the baseline scaling.

Let $\mathcal C$ be the real span of the off-diagonal numerator matrices. Give its coefficients the Hilbert--Schmidt orthonormal physical-coordinate norm
\[
 |X|_W^2=\sum_\mu g_W(X_\mu),\qquad X=\sum_\mu C_\mu\otimes X_\mu.
\]
On the full selected complex-coordinate space,
\begin{equation}\label{eq:crossnorm}
 |X|_W^2=4\sum_\alpha\ip{Z_\alpha}{\J_{W,W}^{-1}(Z_\alpha)}.
\end{equation}
The same identity restricts to $\mathcal C$. Any physical cross direction orthogonal to $\mathcal C$ is invisible to both signal lists and will require no coercivity. From \eqref{eq:GammaK} and the kernel gap we get the exact cross gap
\begin{equation}\label{eq:crossgap}
 \Gamma_{\bar R}(X)\geq\gamma_{\rm cross}|X|_W^2,
 \qquad \boxed{\gamma_{\rm cross}=2\eta/\lambda}.
\end{equation}

For a negative rectangular kernel witness at $R,S$, use effective baseline $R\oplus S$ on a direct-sum reference and put each $Z_\alpha$ only in its $R$-to-$S$ reference block. The square-matrix form restricts exactly to the rectangular Sylvester form. Formula~\eqref{eq:GammaK} is strictly negative. Realize $R\oplus S$ by faithful physical lower padding using \eqref{eq:effective}. If necessary project the tangent onto $\mathcal C$; its signal outputs and negative value are unchanged. This constructs a faithful physical-block-diagonal negative slice witness.

\subsection{Completing the measurement comparison globally}\label{sec:completion}
So far the desired comparison is exact only at block-diagonal bases
and cross-block tangents. Complete order asks for all bases and all
tangents. Two additions close this gap. Pairing each signal outcome
with its negative cancels odd perturbation terms and leaves an exact
resolvent square. Additional block-diagonal measurements then dominate
the remaining tangent directions.

There is one unavoidable null direction: a perturbation of the
untouched reference is seen equally by every trace-preserving channel.
We first subtract that common reference score. Only after taking this
quotient can the additional measurements supply a coercive bound.
The original negative witness lies entirely in the cross-block slice,
so these additions leave its sign unchanged.

\subsubsection{Signal pairs and informationally complete padding}
Given $(D_i)$ and $O_i^E,O_i^F$ above, define signal POVMs
\[
 E_{i,\pm}=(D_i\pm\delta O_i^E)/2,\qquad
 F_{i,\pm}=(D_i\pm\delta O_i^F)/2.
\]
Their sums are $I$. For sufficiently small rational $\delta>0$, every effect is strictly positive.
Choose a strictly positive rational block-diagonal informationally complete POVM $(G_h)$ whose real span is the entire physical block-diagonal Hermitian subspace. For example, for a rational Hermitian basis $(B_\mu)$ choose sufficiently small rational $t>0$ and use effects $(I\pm tB_\mu)/(2L)$, where $L$ is the number of basis elements. This gives exact normalization and spanning.

If $(\widetilde B_\mu)$ is an orthonormal basis of that subspace, let
\[
 g_{h\mu}=\Tr(G_h\widetilde B_\mu),\qquad
 c>0\quad\text{be a certified lower bound for }\lambda_{\min}\Bigl(\sum_hg_hg_h^{\mathsf T}\Bigr).
\]
Such a positive rational lower bound is effectively computable by finite algebraic estimates. The basis used for estimates need not be rational; all physical effects are rational.
The final source POVM consists of $E_{i,\pm}/2$ and $G_h/2$. The final target consists of $F_{i,\pm}/2$ and a single erasure effect $I/2$. They are normalized strictly positive rational POVMs once $\delta$ is chosen.

\subsubsection{A reference score gauge}
The following subtraction is the SLD analogue of removing a nuisance
score common to two statistical experiments. For a faithful
physical-reference base $R$, let $W=\Tr_HR$. For a Hermitian tangent $X$, put
\[
 A=\Om_W^{-1}(\Tr_HX),\qquad X'=X-\Om_R(I_H\otimes A).
\]
Then $\Tr_HX'=0$. Every physical trace-preserving channel $\Phi$ obeys
$\Phi_R(\Om_R(I\otimes A))=\Om_{\Phi_R(R)}(I\otimes A)$.
Expansion of the inverse-metric square shows
\[
 g_{\Phi_R(R)}(\Phi_R(X'))-g_{\Phi_R(R)}(\Phi_R(X))
 =-2\Tr[X(I\otimes A)]+\Tr[R(I\otimes A^2)],
\]
independently of $\Phi$. Every source-minus-target difference is therefore unchanged by this gauge.

Decompose $X'=Y+X_{\mathcal C}+X_{\rm inv}$ into physical diagonal, relevant cross, and invisible cross parts. The erasure branch sees zero. The source padding sees only $Y$ and contributes at least
\begin{equation}\label{eq:paddingcoercivity}
 \sum_hg_{\Tr_H(G_hR)}(\Tr_H(G_hY))\geq c|Y|_W^2.
\end{equation}
Indeed $G_h\leq I$ makes its base at most $W$, so inverse Jordan ordering bounds each term below by its $W$-norm; the frame lower bound gives the last inequality. The gauge is essential: no false coercivity assertion is made on reference-only tangents before this quotient.

\subsubsection{An exact paired resolvent identity}
For one signal outcome on either side abbreviate
\[
 R_i=\Tr_H(D_iR),\quad V=\Tr_H(OR),\quad
 U=\Tr_H(D_iY),\quad Z=\Tr_H(OX_{\mathcal C}),
\]
\[
 J=\Om_{R_i},\quad K=\Om_V,\quad
 u=J^{-1/2}U,\quad z=J^{-1/2}Z,\quad T=J^{-1/2}KJ^{-1/2}.
\]
The sum of the two sign-outcome Fisher costs is exactly
\begin{equation}\label{eq:pairedidentity}
 F_{\rm pair}=\norm u^2+
       \delta^2\ip{z-Tu}{(I-\delta^2T^2)^{-1}(z-Tu)}.
\end{equation}
To verify it, write the pair as one half the sum of the inverse quadratic forms of $(u\pm\delta z,I\pm\delta T)$. The even inverse average is $(I-\delta^2T^2)^{-1}$ and the odd difference is $-\delta T(I-\delta^2T^2)^{-1}$. Expanding proves the completed square. Every odd order cancels. The base term $\norm u^2$ is identical on source and target and cancels in their difference.

\subsubsection{Controlling all tangent directions}
Let $\bar R$ be the physical block pinching of $R$, which leaves $R_i$
and $W$ unchanged. Put $a=|X_{\mathcal C}|_W$, $b=|Y|_W$ and
$\gamma=\gamma_{\rm cross}$. The paired identity has leading term
$\delta^2\Gamma_{\bar R}(X_{\mathcal C})$, with its known positive cross gap.
Its remaining mixed and resolvent terms admit bounds in these same two
norms, uniformly in the reference dimension and the conditioning of $R$.
Appendix~\ref{app:completion-bounds} gives explicit rational constants
$C_0>0$ and smallness conditions on $\delta$ for which
\[
 \Delta_{\rm signal}\geq\delta^2\bigl[\gamma a^2/4-C_0b^2\bigr].
\]
Here $\Delta_{\rm signal}$ is the source-minus-target Fisher difference
of the signal POVMs. Informationally complete padding supplies the
missing $c b^2$. Since signal and padding have equal final weights,
\begin{equation}\label{eq:final-completion-bound}
 2\Delta_{\rm final}\geq\frac{\delta^2\gamma}{4}a^2
                          +(c-\delta^2C_0)b^2.
\end{equation}
Choose a positive dyadic $\delta$ satisfying those smallness conditions
and $\delta^2C_0\leq c$. The same conditions make every effect strictly
positive. All choices depend only on the finite physical effect lists.
Thus the cross gap absorbs mixed errors, while the additional
measurements absorb the remaining diagonal loss.

\begin{proposition}[Global completion]\label{prop:completion}
The preceding finite rational construction converts the supplied kernel gap into complete SLD dominance of the final source POVM over the target POVM. A negative kernel witness converts into a genuine finite faithful SLD violation.
\end{proposition}
\begin{proof}
The positive assertion was proved for every faithful base and every Hermitian tangent after an invariant gauge, so it is complete dominance.
For the negative assertion use the physically block-diagonal base and pure cross tangent of Section~\ref{sec:realization}. Then $V=0$ and $U=0$ in every pair, and both padding tangents vanish. The final difference is exactly
\[
 \frac{\delta^2}{2}\Gamma_R(X)<0.
\]
It is an exact metric witness with no perturbative error. If the base is unnormalized, divide both it and the tangent by its trace; the difference is divided by the same positive scalar. The tangent is traceless, and the base is faithful.
\end{proof}

\section{Decidability at fixed size and undecidability in general}\label{sec:computability}
Apply the game reduction with $r=3/4$ and $\gamma=1/4$. In the nonhalting case the external game has $\omega^*\leq1/2=r-\gamma$, so Proposition~\ref{prop:gamepoly} gives a uniform polynomial gap $g=\gamma/2=1/8$. Lemma~\ref{lem:compiler} yields a positive inverse-kernel gap, and Proposition~\ref{prop:completion} yields complete SLD dominance.

In the halting case the game has a finite perfect strategy; in particular it has a finite strategy scoring above $7/8=r+\gamma/2$. The faithful polynomial witness transfers exactly through the graph compiler and the negative POVM slice. Complete SLD dominance fails. Every output operation uses finite rational arithmetic and effective bounds; no witness dimension is needed to compute the POVMs. We have therefore reduced halting to failure and nonhalting to dominance.

\subsection{Failure is recursively enumerable}
Enumerate reference dimensions and rational complex faithful density matrices $\rho$ together with rational complex traceless Hermitian tangents $H$. Exact rational linear algebra decides Hermiticity, normalization and strict positive definiteness. For each strictly positive rational POVM and faithful rational input the output blocks are positive definite and rational. Solve each rational Sylvester system
\[
 \Om_{\rho_i^E}(L_i)=H_i^E
\]
exactly. Its Fisher value is rational, so the source-minus-target sign is decidable.
Every strict real violation persists on an open neighborhood by continuity of inversion on positive definite matrices. Rational faithful density matrices and rational traceless Hermitian tangents are dense in the required affine spaces. Thus the enumeration eventually detects every failure. It may run forever precisely on dominating pairs.

The same upper bound holds for arbitrary rational-complex Choi channel
pairs. Their faithful rational inputs have rational output bases and
tangents. On the full output space, solve the possibly singular rational
linear system $\Omega_A(L)=K$. A solution exists because $A$ is faithful
on the fixed channel support and $K$ is supported there. Rational Gaussian
elimination supplies a rational solution; its value $\operatorname{Tr}KL$
is independent of the unconstrained kernel block. Continuity on the fixed
effective supports again makes rational witnesses complete. Strictly
positive measurement pairs already give hardness for this larger class.

Failure is in $\RE$ and is $\RE$-hard by the halting reduction; hence it
is $\RE$-complete. The dominating set is $\coRE$-complete. By
Section~\ref{sec:entropy}, exactly the same set of pairs defines the
unrestricted entropy order, proving the order classifications of
Theorem~\ref{thm:main}.

\subsection{No computable sufficient SLD reference cutoff}
For a fixed reference dimension $n$, existence of a faithful SLD violation is a first-order real-algebraic question. Use real and imaginary matrix coordinates for $\rho,H,L_i$; impose trace and Hermiticity constraints, positive definiteness by principal-minor conditions, and the polynomial Sylvester equations. The Fisher difference is polynomial in these variables once the scores $L_i$ are included. Real quantifier elimination therefore decides whether a violation exists at that fixed size.

Suppose a total computable bound $b(E,F)$ were sufficient to detect every
failure. Compute it and decide the finitely many reference sizes
$1,\ldots,b(E,F)$ by quantifier elimination. Absence of a violation
would certify complete dominance, while its presence would certify
failure. This contradicts undecidability and proves the reference-cutoff
assertion of Theorem~\ref{thm:main}.

This argument specifically establishes the reference-cutoff obstruction for SLD tests. The entropy decision problem is equally undecidable by order equivalence; no fixed-dimension algorithm for transcendental entropy formulas is assumed in the cutoff argument.

\section{A bounded defect and fixed-error inapproximability}\label{sec:quantitative-reduction}
Exact-order undecidability does not by itself rule out approximation:
the violating entropy difference could be too small to resolve.
To prove Theorem~\ref{cor:fixederror}, we first bound the defect
$\mathcal V$ from~\eqref{eq:defectvalue} and prove its additivity.
We then obtain a positive margin computable from the game, despite the
unknown witness dimension. Tensor powers amplify that margin to any
fixed numerical scale.

\subsection{A bounded, additive information defect}\label{sec:defect}
Although each output divergence can contain arbitrarily much reference
information, both measurements retain exactly the same reference.
Subtracting its divergence exposes the bounded contribution of the
measurement outcome.

\begin{lemma}[Boundedness of the defect]\label{lem:boundeddefect}
If $a_jI\leq F_j\leq b_jI$ with $a_j>0$, then
\[
 0\leq\mathcal V(E,F)\leq\max_j\log(b_j/a_j)<\infty.
\]
\end{lemma}
\begin{proof}
For any strictly positive POVM $M=(M_i)$, choose $\alpha_iI\leq M_i\leq\beta_iI$ with $\alpha_i>0$. Let $\rho_R,\sigma_R$ be the reference marginals and $\rho_i,\sigma_i$ the measurement output blocks. Positivity of partial trace gives
$\alpha_i\rho_R\leq\rho_i\leq\beta_i\rho_R$, and similarly for $\sigma_i$. Operator monotonicity of logarithm implies
\[
 (\log\alpha_i)I\leq\log\rho_i-\log\rho_R\leq(\log\beta_i)I,
\]
with the same bounds for $\log\sigma_i-\log\sigma_R$.
Since $\sum_i\rho_i=\rho_R$, the reference contribution cancels exactly in
\begin{align*}
 G_M(\rho,\sigma)
 &: =D(\mathcal M_R(\rho)\Vert\mathcal M_R(\sigma))-D(\rho_R\Vert\sigma_R)\\
 &=\sum_i\Tr\rho_i\bigl[(\log\rho_i-\log\rho_R)
                         -(\log\sigma_i-\log\sigma_R)\bigr].
\end{align*}
Data processing under forgetting the outcome gives $G_M\geq0$; the displayed logarithm bounds give $G_M\leq\max_i\log(\beta_i/\alpha_i)$.
The defect in \eqref{eq:defectvalue} equals $G_F-G_E$, yielding the upper bound. Taking $\rho=\sigma$ proves nonnegativity of the supremum.
\end{proof}

\begin{proposition}[Additivity and effective lower bounds]\label{prop:defect-additivity}
For strictly positive POVM pairs,
\[
 \mathcal V(E_1\otimes E_2,F_1\otimes F_2)
 =\mathcal V(E_1,F_1)+\mathcal V(E_2,F_2).
\]
The value $\mathcal V(E,F)$ is lower semicomputable on rational-complex
strictly positive POVMs: an algorithm enumerates rational lower bounds
converging to it. Its strict-positivity set is $\RE$-complete.
\end{proposition}
\begin{proof}
For the upper bound, insert $\mathcal F_1\otimes\mathcal E_2$ between
$\mathcal E_1\otimes\mathcal E_2$ and
$\mathcal F_1\otimes\mathcal F_2$. Each increment is a one-factor
defect with all other inputs and outputs treated as an untouched
reference, hence is bounded by the corresponding $\mathcal V$.
Faithful input pairs remain faithful block-output pairs under a strictly
positive measurement: an effect $M_j\geq a_jI$ gives an output block at
least $a_j$ times the faithful reduced input. Thus both one-factor bounds
apply. Product faithful witnesses and relative-entropy additivity give
the reverse inequality, by approaching the two suprema.

For lower semicomputability, enumerate reference dimensions and rational
faithful state pairs. Their output entropies and relative entropies are
computable in fixed dimension; dovetailed certified lower bounds and
running maxima approach the supremum by density and continuity. Finally
$\mathcal V>0$ is exactly failure of complete entropy order: a strict
boundary violation can be made faithful by a common regularization, or
one can use the saturated construction from a finite faithful SLD
violation. Theorem~\ref{thm:order-undecidability} gives $\RE$-completeness.
\end{proof}

Boundedness alone does not provide a computable approximation procedure. To rule one out we need more than the strict witnesses used in the exact-order reduction: their absolute entropy margin must have a positive lower bound computable from the game, without knowing the strategy dimension. The following two sections establish this extra normalization.

\subsection{A witness margin independent of the strategy dimension}\label{sec:ME}
The exact-order reduction can tolerate an arbitrarily small violation.
Approximation hardness cannot: it needs a positive entropy margin
computable from the game description. Simply normalizing a large witness
may destroy such a margin. We avoid that loss by choosing a maximally
entangled strategy sector. Its word matrices have operator norm of order
$\ell^{-1/2}$, where $\ell$ is the unknown local dimension. Normalizing
the baseline by $\ell$ and the tangent by $\sqrt\ell$ then cancels the
dimension in the Fisher quadratic form.

Here we use the finite perfect PCC strategy supplied by
\cite[Theorem 12.6, p.~172; Definitions 5.9--5.11, pp.~51--52]{mip}.
Recall its consistency condition: every answer projector $M$ in either
family satisfies
\begin{equation}\label{eq:PCCconsistency}
 (M\otimes I)\psi=(I\otimes M)\psi.
\end{equation}
The additional question-pair commutation condition in PCC is not needed below.

\begin{lemma}[A perfect maximally entangled sector]\label{lem:MEsector}
A finite perfect strategy with the consistency property \eqref{eq:PCCconsistency} has a finite perfect maximally entangled strategy obtained by restriction to a Schmidt sector.
\end{lemma}
\begin{proof}
Write $\psi=\vecop C$, with $\norm C_{\HS}=1$. Consistency says $MC=CM^{\mathsf T}$. Since $M$ is Hermitian, its adjoint relation gives
\[
 MCC^*=CM^{\mathsf T}C^*=CC^*M.
\]
Thus every Alice answer projector preserves the spectral sectors of her reduced state $CC^*$. The same reasoning for the other family proves that every Bob answer projector preserves the matching sectors of $(C^*C)^{\mathsf T}$. For each positive Schmidt eigenvalue $\lambda$ of multiplicity $d_\lambda$, the state decomposes as
\[
 \psi=\sum_\lambda\sqrt{\lambda d_\lambda}\,\psi_\lambda,
 \qquad \sum_\lambda\lambda d_\lambda=1,
\]
where $\psi_\lambda$ is a unit maximally entangled vector between the matching $d_\lambda$-dimensional sectors. Sector preservation and orthogonality make every game probability the corresponding convex combination of sector probabilities. Since payoffs lie in $[0,1]$, a score of one forces each nonzero sector to score one. Restrict both measurement families to any such sector.
\end{proof}

This is a property of the hard game family. No maximally entangled optimality assertion for arbitrary games is used.

\subsubsection{Faithful Choi regularization with a fixed marginal}
Keep $r=3/4$, $\gamma=1/4$ in the reduction. Let $a=2MK$ be the initial physical dimension and let $L=N_w$ be the compiler node count. Use lower physical dimension $q_0=\lceil L/a\rceil$ in Section~\ref{sec:realization}. Write $\lambda>0$ for its baseline scaling and $\delta_s>0$ for the signal parameter of Section~\ref{sec:completion}. All are computed from the game.

Choose rational $B_{\deg}\geq\sum_w|w|\abs{c_w}$ for the centered-letter polynomial $F=\sum_wc_wT_w$, and put
\begin{equation}\label{eq:ereg}
 e=\min\{1/2,\gamma/(8\max\{1,B_{\deg}\})\}.
\end{equation}
A perfect maximally entangled strategy, together with the Bell anchor, has local dimension $\ell$ and root $z=\vecop(I_\ell)/\sqrt\ell$ after choosing local bases. Its Choi baselines have reference marginal $I_\ell$. Regularize them by
\[
 R_e=(1-e)R_0+e(I_a/a)\otimes I_\ell,
 \qquad S_e=(1-e)S_0+e(I_a/a)\otimes I_\ell.
\]
Their marginals stay fixed and
\begin{equation}\label{eq:choiscale}
 (e/a)I\leq R_e,S_e\leq aI.
\end{equation}
For the upper bound, any positive block matrix with physical partial trace $I$ obeys
$R\leq a\sum_i|i\rangle\langle i|\otimes R_{ii}\leq aI$
by the pinching inequality and $\sum_iR_{ii}=I$.
The perfect honest polynomial expectation is $r-1=-\gamma$. Every centered letter is multiplied by $1-e$, so
\begin{equation}\label{eq:MEpolygap}
 \ip z{F(T_e)z}\leq-\gamma+eB_{\deg}\leq-\gamma/2.
\end{equation}

\subsubsection{Operator norm control of word witnesses}
At these marginal-identity baselines, $D=2I$. Upon reshaping, each normalized positive-effect letter acts as
\[
 Z\longmapsto(C_AZ+ZD_A)/2,\qquad 0\leq C_A,D_A\leq I,
\]
up to the fixed vectorization transpose. It therefore contracts operator norm. Starting from $I_\ell/\sqrt\ell$, every word-node matrix has operator norm at most $1/\sqrt\ell$. The exact graph coordinates $U_w=\sqrt2z_w$ have reshaped norms at most $\sqrt2/\sqrt\ell$.

On the reference $\C^\ell\oplus\C^\ell$, put these matrices in the upper-right reference block of the $L$ selected physical cross coordinates. Let $Z$ be the resulting rectangular physical block and $X=\bigl(\begin{smallmatrix}0&Z\\Z^*&0\end{smallmatrix}\bigr)$ the Hermitian physical-cross tangent. Triangle inequality gives
\begin{equation}\label{eq:MEtangent}
 \Tr X=0,\qquad\norm X\leq2L/\sqrt\ell.
\end{equation}
The operator norm, rather than only a Hilbert--Schmidt bound, is the reason maximally entangled completeness is useful here.

\subsubsection{Physical padding and a dimension independent Fisher gap}
Let $R_{\rm eff}=R_e\oplus S_e$, and define the physical-block-diagonal baseline
\[
 T_{\rm low}=\frac e{2q_0}I_{q_0}\otimes I_{2\ell},\qquad
 R_{\rm top}=R_{\rm eff}-\frac e{2a}I_a\otimes I_{2\ell},\qquad
 \Theta_0=\diag(R_{\rm top},T_{\rm low}).
\]
Its effective baseline \eqref{eq:effective} is exactly $R_{\rm eff}$, its reference marginal is $I_{2\ell}$, and $\Tr\Theta_0=2\ell$. Moreover
\[
 \frac e{2\max\{a,q_0\}}I\leq\Theta_0\leq aI.
\]
Normalize by
\begin{equation}\label{eq:MEnormalize}
 \rho=\Theta_0/(2\ell),\qquad H=X/\sqrt\ell,
 \qquad h=\frac{8L\max\{a,q_0\}}e.
\end{equation}
Equations~\eqref{eq:MEtangent}--\eqref{eq:MEnormalize} imply
\[
 \frac e{4\max\{a,q_0\}\ell}I\leq\rho\leq\frac a{2\ell}I,
 \qquad\norm H\leq\frac{2L}{\ell},\qquad -h\rho\leq H\leq h\rho.
\]
Let $\alpha>0$ be a certified rational lower bound for every final effect on both sides. For either final channel $\Phi$, set $A_\Phi=\Phi_R(\rho)$ and $K_\Phi=\Phi_R(H)$. Since $\rho_R=I_{2\ell}/(2\ell)$, every outcome block obeys
\[
 \frac\alpha{2\ell}I\leq(A_\Phi)_j\leq\frac1{2\ell}I.
\]
Thus each full output state has condition number at most $\kappa=1/\alpha$, independently of $\ell$. Positivity also preserves $-hA_\Phi\leq K_\Phi\leq hA_\Phi$.

For the unnormalized base and cross tangent, the exact graph identity and \eqref{eq:GammaK} give
\[
 \Gamma_{\Theta_0}(X)=\frac8\lambda\ip z{F(T_e)z}.
\]
The final signal/padding branch weight is $1/2$ and its signal factor is $\delta_s^2$. Hence the source-minus-target Fisher difference is at most $-2\delta_s^2\gamma/\lambda$ on $(\Theta_0,X)$. The change to $(\rho,H)$ multiplies this difference by $2$, because the metric is inverse-linear in its base and quadratic in its tangent. Consequently
\begin{equation}\label{eq:MEFishergap}
 g_{A_{\mathcal F}}(K_{\mathcal F})-g_{A_{\mathcal E}}(K_{\mathcal E})
 \geq\delta_G,\qquad \delta_G=4\delta_s^2\gamma/\lambda>0.
\end{equation}
All three constants $h,\kappa,\delta_G$ are positive rational bounds computable solely from the game description. Neither the faithful normalization nor the absolute Fisher gap loses an unknown factor of the strategy dimension.

\subsection{Converting a Fisher gap to an effective entropy gap}\label{sec:uniformmargin}
A positive Fisher gap is still an infinitesimal statement. The
reference filter of Section~\ref{sec:entropy} must now be chosen at a
finite resolution, and its perturbation at a finite size. Two bounds
make that choice effective: an output condition-number bound controls
the filter error, and a relative tangent bound controls the logarithm's
Taylor remainder. Both bounds above are independent of the strategy
dimension.

\begin{lemma}[Uniform entropy witness]\label{lem:uniformentropy}
Suppose a faithful input state $\rho$ and Hermitian $H$ satisfy $-h\rho\leq H\leq h\rho$ for rational $h>0$. Suppose both effective output states of channels $\mathcal P,\mathcal Q$ have condition number at most rational $\kappa\geq1$, and their target-minus-source SLD gap is at least rational $d_0>0$. There is a computable rational $\varepsilon_0>0$ and a finite auxiliary reference factor depending only on $h,\kappa,d_0$, for which faithful input state pairs attain target-minus-source Umegaki gap at least $\varepsilon_0$.
\end{lemma}

The proof chooses a narrow enough finite filter to retain half the
Fisher gap, adds a small faithful component to the numerator, and then
chooses a perturbation for which the quadratic gain dominates the cubic
remainder. Appendix~\ref{app:entropy-margin} gives all rational choices
and estimates. The auxiliary dimension and the positive margin depend
only on $h,\kappa,d_0$, not on the original reference dimension.
They need not be efficient bounds. As throughout, the two reference
marginals may differ.

\subsection{Approximation remains undecidable}\label{sec:additive}
\begin{theorem}[No total additive approximation algorithm]\label{thm:additive}\label{thm:defect-inapproximability}
There is no total algorithm which, given rational complex strictly positive POVMs $E,F$ and rational $\varepsilon>0$, returns a rational $v$ satisfying
\[
 |v-\mathcal V(E,F)|\leq\varepsilon.
\]
The conclusion holds with the supremum in \eqref{eq:defectvalue} restricted to faithful state pairs, for which the value is finite and nonnegative.
\end{theorem}
\begin{proof}
Given a Turing machine, compute its hard game and the POVMs from the preceding reduction. In the nonhalting case complete SLD and therefore complete entropy dominance hold, so $\mathcal V=0$.
In the halting case Lemma~\ref{lem:MEsector} gives a perfect maximally entangled strategy. Section~\ref{sec:ME} supplies a faithful Fisher witness and game-computable rational constants $h,\kappa,\delta_G$ satisfying Lemma~\ref{lem:uniformentropy}. Apply that lemma with $d_0=\delta_G$ to compute a positive rational $\varepsilon_G$ and a faithful entropy witness with defect at least $\varepsilon_G$. All constants can be computed without finding the strategy or its dimension. Thus halting implies $\mathcal V\geq\varepsilon_G$.

A purported approximation algorithm at tolerance $\varepsilon_G/4$ would return $v\leq\varepsilon_G/4$ in the nonhalting case and $v\geq3\varepsilon_G/4$ in the halting case. Comparing with $\varepsilon_G/2$ would decide halting, a contradiction.
\end{proof}

The primitive gap $\varepsilon_G$ depends effectively on the game. This is enough to amplify to a universal numerical accuracy obstruction.

\begin{proof}[Proof of Theorem~\ref{cor:fixederror}]
For the hard pair compute the primitive margin $\varepsilon_G>0$ and
choose $k=\lceil4c/\varepsilon_G\rceil$. Tensor-product effects are
rational, strictly positive and normalized. By
Proposition~\ref{prop:defect-additivity}, the nonhalting branch has
defect zero and the halting branch has defect at least
$k\varepsilon_G\geq4c$. An additive-$c$ approximation lies at most at
$c$ in the first case and at least at $3c$ in the second. Thresholding
at $2c$ decides halting.
\end{proof}

Tensor amplification is a computable reduction, without an output-size bound. Its effective primitive margin is essential: qualitative order undecidability alone would not prove the fixed-error result.

A bare approximate reference-dimension cutoff, without an effective fixed-reference optimization routine, is a separate question. Fixed-reference faithful state pairs can still be arbitrarily ill conditioned. The argument above therefore makes no unqualified approximate-reference-cutoff claim. It does exclude a cutoff together with a total fixed-reference approximation procedure sufficient to approximate $\mathcal V$ at every requested accuracy.

\section{Scope and further questions}
The comparison studied here allows every finite quantum reference and
every pair of states, with no equality constraint on their reference
marginals. It is weaker than requiring a physical degrading map;
comparison by guessing probability or min-entropy has a different
relation to degradation~\cite{buscemi,buscemidatta}. The complement
reversal is a statement about these complete information orders, not
about replacing a genuine environment by an algebraically convenient
channel.

The hardness construction uses generic complex effects and opposite
Pauli chirality. It does not automatically apply to real or
transpose-compatible subclasses, fixed input dimension, or numerical
contraction coefficients. Its inverse kernels act on a spatial
two-factor domain. A compression mixing those factors can destroy that
domain, so general free-spectrahedral results~\cite{free} do not supply
a reference cutoff without a domain-preservation argument.

The companion capacity manuscript~\cite{capacitycompanion} uses the
structural equivalences and the rational halting reduction to construct
one memoryless channel whose ordinary private and quantum capacities
are positive exactly when the order fails. That positivity compiler
provides no fixed positive capacity gap. The approximation obstruction
proved here concerns $\mathcal V$, and does not establish additive
inapproximability of those capacities.

\appendix
\section{The anchor and smoothing estimates}\label{app:anchor-estimates}
These estimates justify the local rounding in
Section~\ref{sec:game-reduction}. The first recovers a balanced Bell
sector without inverting a small marginal eigenvalue. The second shows
that the local averaging contraction filters precisely the same energy.

\subsection{Conditioning-independent anchor rigidity}\label{app:anchor-proof}
\begin{proof}[Proof of Lemma~\ref{lem:anchor}]
Write $L_i=px_ip$, $R_i=qy_iq$, and $U_i=L_i-R_i$. The column $C:v\mapsto(pv,qv)$ is an isometry, and $T_i=C^*\pi_iC$ for $\pi_i=x_i\oplus y_i$. The residual $\rho_i=\pi_iCv-CT_iv$ has norm squared $e_i(v)$. Opposite chirality gives, for cyclic $(i,j,k)$,
\begin{equation}\label{eq:commres}
 \norm{[T_i,T_j]v+2\mathrm i U_kv}\leq\sqrt{e_i(v)}+\sqrt{e_j(v)}.
\end{equation}
Indeed compare $T_iT_jv$ with $C^*\pi_i\pi_jCv$ and reverse $i,j$. Hence
\begin{equation}\label{eq:Ubound}
 \sum_k\norm{U_kv}^2\leq\tfrac34c(v)+\tfrac32e(v).
\end{equation}
The same comparison using the anticommutator gives
$\norm{\{T_i,T_j\}v}\leq\sqrt{e_i(v)}+\sqrt{e_j(v)}$ for $i\ne j$.

The conditioning-free step is an inverse-root identity. Put
\[
 A=r^{-1},\quad B=s^{-1},\quad F=A+B,\quad a=A^{1/2},\quad b=B^{1/2},
 \quad \xi=F^{-1/2}v,\quad \alpha=a\xi,\quad\beta=b\xi.
\]
All functions of $A,B$ commute, while $[b,x_i]=[a,y_i]=0$. The orthogonal complement column to $C$ is $(q,-p)$, so
\[
 e_i(v)=\norm{d_i}^2,\quad
 d_i=F^{-1/2}ab(x_i-y_i)\xi,\quad
 U_iv=F^{-1/2}(Bx_i-Ay_i)\xi.
\]
Adding these formulas gives the exact identity
\begin{equation}\label{eq:inverseanchor}
 x_i\beta-y_i\alpha
 =F^{1/2}(a+b)^{-1}(U_iv+d_i).
\end{equation}
Its multiplier has norm at most one because $\sqrt{a^2+b^2}/(a+b)\leq1$ in commuting functional calculus. Therefore
\[
 E_*:=\sum_i\norm{x_i\beta-y_i\alpha}^2
 \leq2\sum_i(\norm{U_iv}^2+e_i(v))\leq5\delta(v).
\]
The commuting involutions $c_i=x_iy_i$ satisfy $\sum_i c_i=4P-I$. Decomposing into $P,Q$ gives
\begin{align*}
 E_*={}&3\norm{P(\alpha-\beta)}^2+3\norm{Q\alpha}^2+3\norm{Q\beta}^2
              +2\Rea\ip{Q\alpha}{Q\beta}.
\end{align*}
It follows that
\[
 \norm{\alpha-\beta}^2\leq E_*,\qquad
 \norm{Q\alpha}^2+\norm{Q\beta}^2\leq E_*/2.
\]
The scalar inequality
$\abs{\sqrt{a^2+b^2}-(a+b)/\sqrt2}\leq\abs{a-b}/\sqrt2$
shows $\norm{v-(\alpha+\beta)/\sqrt2}\leq\norm{\alpha-\beta}/\sqrt2$.
Thus $\norm{Qv}\leq\sqrt{2E_*}$. Moreover
\[
 jv=(b-a)(b+a)F^{-1/2}\xi,\qquad
 \norm{jv}\leq\sqrt2\norm{\alpha-\beta}\leq\sqrt{2E_*}.
\]
This proves the first two bounds in \eqref{eq:anchorbound}; the others use
$\abs{\sqrt{(1+t)/2}-1/\sqrt2}\leq\abs t/\sqrt2$ for $-1\leq t\leq1$.

For the action bounds write the components of $\rho_i$ as
$a_i'=x_ipv-pT_iv$, $b_i'=y_iqv-qT_iv$. Then
\[
 U_iv=jT_iv+pa_i'-qb_i',\qquad
 \norm{jT_iv}\leq\norm{U_iv}+\sqrt{e_i(v)}.
\]
For cyclic $(i,j,k)$, the individual commutator residual gives
\begin{align*}
 \norm{U_iv}+\sqrt{e_i(v)}
 &\leq\tfrac12\norm{[T_j,T_k]v}
       +\tfrac12\sqrt{e_j(v)}+\tfrac12\sqrt{e_k(v)}+\sqrt{e_i(v)}\\
 &\leq\tfrac{\sqrt7}{2}\sqrt{\delta(v)}
 \leq2\sqrt{\delta(v)}.
\end{align*}
Expanding $T_iv-x_iv$ with these residuals and the preceding scalar weight estimates gives
\[
 \norm{T_iv-x_iv}\leq\norm{U_iv}+\norm{jv}+(1+\sqrt2)\sqrt{e_i(v)}
 \leq7\sqrt{\delta(v)}.
\]

Finally let $J_H,J_K$ be fixed local Stinespring isometries for the complete physical algebra. On the enlarged left space extend the weight to
$W_\varepsilon=J_HWJ_H^*+\varepsilon(I-J_HJ_H^*)$, and likewise on the right. For every $\varepsilon>0$ the exact-representation proof applies. On the embedded original tensor product, $D_\varepsilon$ restricts to the original $D$, and the compression of each normalized letter is the original letter. Off-subspace entries applied to an original vector tend to zero: they contain a factor $\sqrt\varepsilon$, while the other original marginal is bounded below for the fixed instance. Uniform boundedness of the letters gives convergence of every fixed finite word. Their energies converge, the local isometries and $P$ remain fixed, and the balance operator on the original subspace is unchanged. Taking $\varepsilon\downarrow0$ proves the claimed UCP version. No uniform convergence rate is required.
\end{proof}

\subsection{Comparison with the smoothing energy}\label{app:smoothing-proof}
\begin{proof}[Proof of Lemma~\ref{lem:energy}]
By Lemma~\ref{lem:anchor}, the $Q$ and $j$ terms cost at most $10\delta(v)$ each, and
$\norm{jx_iv}\leq\norm{jT_iv}+\norm{T_iv-x_iv}\leq9\sqrt{\delta(v)}$.
Thus $E_0\leq263\delta$, yielding the first bound.

For the reverse bound put $h_i=\norm{jx_iv}$, $h_0=\norm{jv}$, and $b=\norm{Qv}$. The exact compression defect is
$d_i=qx_ipv-py_iqv$, with $\norm{d_i}^2=e_i(v)$.
Replacing $p,q$ by $1/\sqrt2$ using the scalar weight estimates, using $\norm{(x_i-y_i)v}\leq2b$ and the cross-party commutations, gives
\[
 \norm{d_i},\ \norm{U_iv}\leq\sqrt2h_0+h_i+2b\leq\sqrt{7E_0(v)}.
\]
Equation~\eqref{eq:commres} gives $\norm{[T_i,T_j]v}\leq4\sqrt{7E_0(v)}$.
Hence $\delta(v)\leq357E_0(v)\leq1785E_M(v)$, and the stated constant 3000 is sufficient.
Finally the scalar inequalities $t^{2n}(1-t)\leq1/(2n+1)$ and $(1-t^n)^2\leq n(1-t)$ on $[0,1]$, applied to $M_0$, prove \eqref{eq:smoothbounds}.
\end{proof}

\section{An effective finite entropy margin}\label{app:entropy-margin}
The qualitative filter limit proves equivalence of orders. For
approximation hardness we need a finite filter and a finite perturbation
whose errors are controlled without a dimension bound. We give explicit,
conservative rational choices; only their computability and positivity
are used in the reduction.

\begin{proof}[Proof of Lemma~\ref{lem:uniformentropy}]
Choose the integer
\begin{equation}\label{eq:marginm}
 m=\max\{6,\lceil288\kappa^2h^4/d_0^2\rceil\},\qquad N=2m+1,\qquad r_0=N+1.
\end{equation}
Use the poles $\lambda_j=1+j/m^3$ and partial-fraction coefficients $c_j$ of Lemma~\ref{lem:filters}. Define positive rational constants
\begin{align}\label{eq:marginconstants}
 \Lambda_0&=\sum_{j=0}^{2m}|c_j|,&q_*&=h\kappa\Lambda_0,&
 j_*&=5^{-(4m+2)}/N,\notag\\
 \eta_0&=\min\{1/4,j_*d_0/(16q_*^2)\},&&&\notag\\
 t_0&=\min\{1/(2q_*),3j_*d_0/(256q_*^3)\},&
 \varepsilon_0&=j_*d_0t_0^2/16.&&
\end{align}
On an auxiliary centre and $N$ leaves take
\[
 W=\diag(1,\lambda_0,\ldots,\lambda_{2m}),\quad
 v=N^{-1/2}\sum_je_{j+1},\quad w=\sum_jc_je_{j+1},
\]
\[
 \tau=vv^*,\quad L=e_0w^*+we_0^*,\quad
 \sigma_{\eta_0}=(1-\eta_0)\tau+\eta_0 I_{r_0}/r_0,\quad Z_0=\Tr W.
\]
The matrices $W,L,\tau,\sigma_{\eta_0}$ are rational even though $v$ contains a square root, and $\norm L\leq\Lambda_0$. Set
\begin{equation}\label{eq:marginstates}
 \alpha=\rho\otimes\sigma_{\eta_0},\qquad
 \beta(t)=(\rho\otimes W+tH\otimes L)/Z_0.
\end{equation}
Both have trace one, since $\Tr L=0$. The numerator is faithful. The relative tangent bound gives
\[
 \norm{(\rho\otimes W)^{-1/2}(H\otimes L)(\rho\otimes W)^{-1/2}}
 \leq h\Lambda_0\leq q_*.
\]
Thus $\beta(t)>0$ and its raw denominator is at least $(\rho\otimes W)/2$ when $|t|\leq1/(2q_*)$.

\emph{Uniform filter error.}
The implemented filter is $F(s)=F_m(s)/\sqrt N$, with mass
$J_m=\int_0^\infty|F(s)|^2ds=I_m/N$.
For the beta-prime density proportional to $f_m^2$, direct integration gives
\[
 \mathbb E(T-1)^2=\frac{2(m+1)}{m(2m-1)}\leq\frac2m\quad(m\geq2).
\]
The multiplicative filter bounds in Lemma~\ref{lem:filters}, including normalization, therefore imply for $\nu_m(ds)=F_m(s)^2ds/I_m$ that
\begin{equation}\label{eq:uniformfiltererror}
 \mathbb E_{\nu_m}|s-1|
 \leq e^{4/m+2/m^2}\sqrt{2/m}\leq3\sqrt{2/m}\quad(m\geq6).
\end{equation}
For eigenvalues $a,b$ of either one output state,
\[
 \frac{|(b+as)^{-1}-(a+b)^{-1}|}{(a+b)^{-1}}
 =\frac{a|s-1|}{b+as}\leq\kappa|s-1|.
\]
Also if $K=A^{1/2}TA^{1/2}$ with $\norm T\leq h$, then
\begin{equation}\label{eq:SLDboundh}
 g_A(K)\leq\Tr(KA^{-1}K)=\Tr(AT^2)\leq h^2.
\end{equation}
The first inequality follows from $2/(a+b)\leq(1/a+1/b)/2$ and Hermiticity of $K$.
Let $h_\Phi$ be the pure-leaf-numerator entropy Hessian for channel $\Phi$. The exact formula \eqref{eq:entropyhessian} and \eqref{eq:uniformfiltererror}--\eqref{eq:SLDboundh} give
\[
 |h_\Phi/J_m-g_{A_\Phi}(K_\Phi)|\leq3\kappa h^2\sqrt{2/m}.
\]
By \eqref{eq:marginm}, the two-channel error is at most $d_0/2$. Hence $h_{\mathcal Q}-h_{\mathcal P}\geq J_md_0/2$.
For $s\in[1,2]$ all $\lambda_j\leq3$, so $F_m(s)^2\geq5^{-(4m+2)}$ and $J_m\geq j_*$. No numerical integration of the large partial-fraction coefficients is needed.

\emph{Dimension independent logarithm derivatives.}
For either output and any auxiliary density matrix $\sigma$, the variable part of its entropy is
\[
 -\Tr[(A\otimes\sigma)\log(B+tY)],\qquad B=A\otimes W,\quad Y=K\otimes L.
\]
If $\mu=\lambda_{\min}(A)$, then $\norm Y\leq h\lambda_{\max}(A)\Lambda_0\leq q_*\mu$.
For $|t|\leq1/(2q_*)$, $B+tY\geq\mu I/2$. Resolvent differentiation gives
\[
 \frac{d^n}{dt^n}\log(B+tY)
 =(-1)^{n+1}n!\int_0^\infty R_t(u)[YR_t(u)]^n\,du,
 \quad R_t(u)=(B+tY+uI)^{-1}.
\]
Taking norms and integrating yields
\[
 \norm{\frac{d^n}{dt^n}\log(B+tY)}
 \leq(n-1)!\left(\frac{\norm Y}{\lambda_{\min}(B+tY)}\right)^n.
\]
Since $\Tr(A\otimes\sigma)=1$, each channel's absolute second derivative at zero is at most $q_*^2$, and its absolute third derivative throughout the interval is at most $16q_*^3$.

\emph{Faithful numerator and a finite perturbation.}
Let $G_\sigma(t)$ be the target-minus-source entropy difference with numerator $\rho\otimes\sigma$ and denominator $\beta(t)$. Saturation gives $G_\sigma(0)=0$. For $\sigma=\tau,I_{r_0}/r_0,\sigma_{\eta_0}$, conjugating the centre coordinate by $-1$ leaves the numerator fixed and sends $L$ to $-L$. Thus $G_\sigma$ is even and $G_\sigma'(0)=0$.
The second denominator derivative is linear in $\sigma$. Hence
\[
 G_\tau''(0)\geq j_*d_0/2,\qquad
 |G_{I_{r_0}/r_0}''(0)|\leq2q_*^2,
\]
and the choice of $\eta_0$ implies
\[
 G_{\sigma_{\eta_0}}''(0)
 \geq\tfrac34(j_*d_0/2)-2\eta_0q_*^2\geq j_*d_0/4.
\]
The two-channel third derivative has absolute value at most $32q_*^3$. Taylor's theorem now gives
\[
 G_{\sigma_{\eta_0}}(t)\geq(j_*d_0/8)t^2-(16/3)q_*^3|t|^3.
\]
At $t=t_0$, the cubic term is at most $(j_*d_0/16)t_0^2$, so the gap is at least $\varepsilon_0$.
Finally $\sigma_{\eta_0}\leq I\leq W$ and the denominator lower bound imply
$\beta(t)\geq\alpha/(2Z_0)$. This inequality survives either channel. Operator monotonicity of logarithm gives each witness divergence in $[0,\log(2Z_0)]$. Thus the construction involves finite faithful divergences and no infinity-minus-infinity expression.
\end{proof}

\section{Uniform bounds for POVM completion}\label{app:completion-bounds}
We justify the estimate used in~\eqref{eq:final-completion-bound} and
make the choice of the signal parameter effective. All norms below
use the common reference marginal $W$, so no smallest eigenvalue of a
reference state enters a constant.

Choose rational lower bounds $D_i\geq d_iI$, $d_i>0$, and certified rational upper bounds in the following definitions:
\begin{align}\label{eq:completionconstants}
 \kappa&\geq\max_{i,s=E,F}\norm{O_i^s}_{\rm op}/d_i,\notag\\
 B_z&\geq\sum_i d_i^{-1}(\norm{O_i^E}_{\HS}^2+\norm{O_i^F}_{\HS}^2),\notag\\
 B_u&\geq2\sum_id_i^{-1}\norm{D_i}_{\HS}^2.
\end{align}
We may take all positive; a zero signal case is trivial. Since $R_i\geq d_iW$ and $-\norm O_{\rm op}W\leq V\leq\norm O_{\rm op}W$, one has $\norm T\leq\kappa$ uniformly. Coefficient-frame Cauchy--Schwarz and inverse Jordan ordering imply
\[
 \sum_{i,s}\norm{z_i^s}^2\leq B_z|X_{\mathcal C}|_W^2,\qquad
 \sum_{i,s}\norm{u_i}^2\leq B_u|Y|_W^2.
\]
For $\delta\kappa\leq1/2$,
\[
 0\leq(I-\delta^2T^2)^{-1}-I\leq\tfrac43\delta^2\kappa^2I.
\]
Let $a=|X_{\mathcal C}|_W$, $b=|Y|_W$, and $\gamma=\gamma_{\rm cross}$. The gap \eqref{eq:crossgap} applies to the pinching of $R$; its $R_i$ and $W$ are exactly unchanged by that pinching. Thus the leading $z$-square source-minus-target difference is at least $\gamma a^2$. Expanding \eqref{eq:pairedidentity}, bounding the mixed terms by Cauchy--Schwarz, and using the last resolvent bound gives
\begin{align}\label{eq:signalerror}
 \delta^{-2}\Delta_{\rm signal}\geq{}&\gamma a^2
 -2\kappa\sqrt{B_zB_u}\,ab-\kappa^2B_ub^2\notag\\
 &-\tfrac83\delta^2\kappa^2(B_za^2+\kappa^2B_ub^2).
\end{align}
This includes all physical coherences through $V$ and $T$.
If
\begin{equation}\label{eq:smallness1}
 \delta^2\leq\frac{3\gamma}{16\kappa^2B_z},\qquad \delta\kappa\leq\tfrac12,
\end{equation}
then the resolvent cross loss is at most $\gamma a^2/2$. Young's inequality absorbs the mixed term using another $\gamma a^2/4$ and $4\kappa^2B_zB_u b^2/\gamma$. The diagonal resolvent loss is at most $(2/3)\kappa^2B_ub^2$. Hence
\begin{equation}\label{eq:signalbound}
 \Delta_{\rm signal}\geq\delta^2\left[\frac\gamma4a^2-C_0b^2\right],\qquad
 C_0=\frac53\kappa^2B_u+\frac{4\kappa^2B_zB_u}{\gamma}.
\end{equation}
The final POVMs give equal weight $1/2$ to signal and padding. Equations~\eqref{eq:paddingcoercivity} and \eqref{eq:signalbound} prove nonnegative total Fisher difference whenever, in addition,
\begin{equation}\label{eq:smallness2}
 \delta^2\leq c/C_0.
\end{equation}
Choose a positive dyadic rational $\delta$ satisfying \eqref{eq:smallness1}--\eqref{eq:smallness2}. The same condition $\delta\kappa\leq1/2$ ensures $D_i\pm\delta O_i^s\geq(d_i/2)I$, so all final effects are strictly positive.

\end{document}